\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{fcheck}[theorem]{Finite check}

\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\Mo}{\mathcal{M}_0}
\newcommand{\OP}{\mathrm{OP}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Gcal}{\mathcal{G}}
\newcommand{\Kt}{\widetilde K}
\newcommand{\Gup}{G_{\uparrow}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\Kinv}{K^{-1}}

\title{Uniqueness of the frustration-free state of the spin-2 AKLT model on line graphs of cubic graphs}
\author{Alexander Ross Cohen\\[8pt]
{\normalsize Other Mindset Lab LLC, Washington, DC, USA. ORCID:}\\
{\normalsize 0009-0006-2755-8313.}\\[8pt]
{\normalsize E-mail: alexander.ross.cohen@gmail.com}}
\date{17 December 2026\\[4pt] {\small doi:10.5281/zenodo.25335569}}
\renewenvironment{abstract}{\vspace{1.2em}\begin{center}\bfseries Abstract\end{center}\noindent\ignorespaces}{\par}

\begin{document}
\maketitle

\begin{abstract}
We prove that the spin-2 Affleck--Kennedy--Lieb--Tasaki (AKLT) model on the kagome lattice has exactly one frustration-free state in
infinite volume, and that its correlations decay exponentially. To our knowledge this is the first proof of either fact for the kagome
lattice. The theorem is wider: it holds, with one rate, on the line graph $L(G)$ of every infinite connected simple graph $G$ in which
every vertex has degree three, with no periodicity, bipartiteness or girth condition. This includes three-dimensional lattices, among
them the hyperkagome lattice and the line graphs of the other 3-coordinated nets (srs, ths, (10,3)-c, (8,3)-a, -b, -c, -n). The state
is pure, the kernel of its GNS Hamiltonian is spanned by the GNS vector, its truncated correlations decay uniformly in the size of the
far support, and every finite-volume ground state agrees with it locally up to an exponentially small error. The method is a
contraction of tree messages in place of a cluster expansion: every frustration-free state is locally a mixture of pinned classical
vertex models (Arovas--Auerbach--Haldane, Kennedy--Lieb--Tasaki), and a message recursion on the vertices of $G$, with messages in a
fixed finite-dimensional cone, contracts in a chi-square norm with rate $\rho=5\sqrt3/9\approx 0.9623$, uniformly in $G$. The two local
contraction bounds are reduced to exact positive-definiteness checks of rational matrices (of sizes $81\times81$ and $24\times24$),
given with multiplied-out certificates and programs that run in seconds. A formal statement of the theorem is proved in Lean from one
named hypothesis, the finite-volume estimate, which is not itself proved in Lean. Nothing is claimed about the spectral gap.
\end{abstract}

\medskip
\noindent\textbf{Keywords:} AKLT model, frustration-free ground state, uniqueness, kagome lattice, hyperkagome lattice, line graphs,
valence-bond solid, exponential clustering, Lean~4

\clearpage

\section{Introduction}\label{sec:intro}

\paragraph{The question.}
Affleck, Kennedy, Lieb and Tasaki introduced valence-bond-solid models: on a graph, put at each site a spin equal to half its
degree and, on each bond, the projection onto maximal total spin of the pair \cite{AKLT87,AKLT88}. In one dimension they
showed that the ground state is nondegenerate, with an energy gap and exponentially decaying correlations \cite{AKLT87}.
In higher dimensions the basic questions (is the frustration-free infinite-volume state unique? is there a gap?) are settled
for only a few lattices. On the hexagonal lattice (spin $3/2$), Kennedy, Lieb and Tasaki \cite{KLT88} proved uniqueness of the
frustration-free state and exponential decay of correlations; for the square lattice (spin 2) they proved exponential decay
of the spin--spin correlation. Uniqueness of the frustration-free state on the undecorated square lattice was, according to
Jackson, Nachtergaele and Young \cite{JNY26}, still open in May 2026. In November 2026 a preprint of Aronow and Lopatto
\cite{AL26} claimed it, together with a uniform spectral gap on large square tori, by comparing the quantum gap with the gap of a
classical block dynamics. By its authors' note that preprint is machine-written under their supervision and comes with a Lean
formalisation; it is not refereed, and we have not checked it. A second preprint \cite{Zhong26} derives a gap with free
boundaries, local topological quantum order and stability, conditionally on one classical hypothesis of \cite{AL26}.
A spectral gap on the hexagonal lattice was established by combining
analytic and numerical methods \cite{LSW20,PW20}; a preprint of Kastoryano \cite{Kast26} gives an analytic proof whose scalar
summability estimate is verified in Lean. For the kagome lattice itself, Guo, Pomata and Wei \cite{GPW21} proved gaps for two
other uniformly spin-2 planar lattices and report that their criterion narrowly fails on kagome. A gap for the kagome lattice, and for the
line graph of every bipartite cubic graph of girth at least six, is claimed in the author's preprint \cite{Class}; that work is
computer-assisted and not refereed, and nothing in the present paper uses it. Absence of magnetic long-range
order in AKLT states on two-dimensional lattices was stated by Parameswaran, Sondhi and Arovas \cite{PSA09} as a consequence of the
Hohenberg--Mermin--Wagner theorem for the classical model; we found no earlier proof of uniqueness of the frustration-free state, or
of exponential decay of its correlations, on kagome or on any other lattice of the class treated here. On Cayley trees, Fannes, Nachtergaele and Werner \cite{FNW92} analysed the
ground states and found N\'eel order, and hence non-uniqueness, for coordination number five or more (see also
\cite{Jackson25}, which gives a criterion for N\'eel order on tree-like graphs built from a repeated cell). Jackson, Nachtergaele
and Young \cite{JNY26} proved, by a cluster
expansion of the Kennedy--Lieb--Tasaki polymer representation, local topological quantum order (and with it uniqueness of
the frustration-free state and gap stability, given a gap) for the hexagonal lattice and for the square lattice with at least one
decorating vertex per edge, which includes the Lieb lattice; uniqueness on decorated hexagonal lattices with five or more
decorating vertices was proved earlier by Lucia, Moon and Young \cite{LMY24}.

The line graph $L(G)$ of a cubic graph $G$ has degree four at every site, so the AKLT model on it is a spin-2 model,
as on the undecorated square lattice; every bond lies in exactly one triangle (corner-sharing triangles, as on the kagome
lattice). We do not know whether the cluster expansions of \cite{KLT88,JNY26} can be made to converge on such lattices; the
method below is different and does not use a cluster expansion. An earlier note of ours treats the case $G=T_3$, the
3-regular tree, whose line graph is the Husimi cactus \cite{Cactus}; there the classical model is a tree and an explicit
recursion suffices. Here $G$ has cycles.

\paragraph{What is new.} As far as a literature search of 17 December 2026 shows (recorded at the public table of
Section~\ref{sec:how}, post \texttt{\#mxrhwpl9-my6iee}), no earlier work other than our note \cite{Cactus} proves or claims uniqueness of the
frustration-free state on the kagome lattice or on another line graph of a cubic graph. Three things are new here. The class of lattices: every infinite connected
simple cubic graph $G$ at once, so the kagome lattice, the Husimi cactus and the line graphs of the three-dimensional nets, with
one rate. The method: a contraction of tree messages in a chi-square norm, in place of a cluster expansion \cite{KLT88,JNY26} or a
coupling of classical dynamics \cite{AL26}. The form of the evidence: two exact finite certificates, blind rederivations by a second
model family, and a formal statement of the theorem proved in Lean from one hypothesis, within a formalisation of the whole argument that is in progress and not complete (Section~\ref{sec:how}).
Machine-checked components are no longer unusual in this area \cite{Kast26,AL26,Lu26}, so no claim of novelty is rested on the
partial formalisation.

\paragraph{The result.}
\begin{theorem}[Main theorem]\label{thm:main}
Let $G$ be an infinite connected simple cubic graph and consider the spin-2 AKLT model on $L(G)$. Then:
\begin{enumerate}
\item[(a)] there is exactly one frustration-free state $\omega_*$ on the quasi-local algebra $\cA$;
\item[(b)] $\omega_*$ is pure, and the kernel of its GNS Hamiltonian is $\C\Omega$;
\item[(c)] for every finite vertex set $H$ of $G$, every $k\ge1$, every $A$ supported on the sites with both ends in $H$, and every local
$B$ whose support consists of sites with both ends at graph distance $>k$ from $H$,
\[ |\omega_*(AB)-\omega_*(A)\omega_*(B)| \le 4K(H)\,\nrm{A}\,\nrm{B}\,\rho^{k-1},\qquad \rho=\tfrac{5\sqrt3}{9},\]
with a constant $K(H)<\infty$ depending only on $H$ (formula \eqref{eq:KH}); it does not depend on $B$ or the size of its support.
\end{enumerate}
Moreover, every finite-volume ground state on a vertex set $\Lambda\supseteq B_k(H)$ is within $K(H)\nrm{A}\rho^{k-1}$ of $\omega_*$ on
such $A$ (Theorem~\ref{thm:G3}(a)). Nothing is claimed about the spectral gap of the model.
\end{theorem}
Every local observable is covered by (a)--(c): its support lies among the sites with both ends in $H$ when $H$ is the set of end
vertices of the sites of its support. $K(H)$ grows exponentially with $|H|$ and contains a positive constant $d_0(H)$ obtained by
compactness, which we do not evaluate.

\paragraph{The proof in one page.}
\emph{Classical representation (Section~\ref{sec:classical}).} In the polynomial (Weyl) representation of spin 2, the kernel of a
sum of AKLT bond projections on a finite volume consists of the products of singlet factors with an arbitrary boundary polynomial
\cite{KLT88,JNY26}, and observables have symbols \cite{AAH88,JNY26}. Consequently the restriction of any frustration-free state to
the interior of a finite vertex set $\Lambda\subset V(G)$ is an average, over boundary directions $\eta$, of a classical measure
$\mu^\eta_\Lambda$ on unit vectors with weight $w_v=\prod_{\{x,y\}\subset T(v)}(1-n_x\cdot n_y)$ at each vertex $v$ of $\Lambda$
(Theorem~\ref{thm:G1}). Uniqueness thus reduces to: $\mu^\eta_\Lambda$ forgets $\eta$ near the centre of $\Lambda$, uniformly.

\emph{Messages (Section~\ref{sec:messages}).} Root a finite piece of $G$ at an edge and integrate everything else: the result,
normalised, is a \emph{message}, a nonnegative quadratic polynomial on $\Sph$ with integral one. Every message lies in the
finite-dimensional convex set $\Mo=\{3\tr(\sigma P(n))\}$ ($\sigma$ a $3\times3$ density matrix, $P(n)$ a rank-one projector).
At the root vertex a message is computed from those of its at most two children; when the two children are connected
elsewhere (cycles), their joint weight is not a product, but it is always a \emph{separable} mixture of products of messages.

\emph{Two step bounds (Sections~\ref{sec:K}--\ref{sec:checks}).} Measure variations of messages in the chi-square norm
$\nrm{d}_m^2=\int d^2/m$. The two-child step contracts by $\sqrt2\,\kappa\le 5\sqrt3/9$ (Theorem~\ref{thm:K}: $\kappa^2\le 25/54$)
for \emph{every} positive joint operator, separable or not; the pin-and-child step contracts by $q_P\le1/\sqrt2$
(Theorem~\ref{thm:P}). Both are proved the same way: a variational (dual) form, a completed square with a polynomial multiplier,
and one exact positive-definiteness check of a rational matrix.

\emph{Contraction and bridge (Sections~\ref{sec:contraction}--\ref{sec:bridge}).} An induction over all finite instances gives,
for directional derivatives of messages with respect to boundary pins, the bound $\rho^k D_0$ when all pins within distance $k$ of
the root are fixed (Theorem~\ref{thm:C10}); integrating along great circles yields boundary insensitivity (H$'$) in the sup norm.
The joint law of the spins on the cut around $H$ is a product of messages by a chain rule; (H$'$) then controls the difference of
two boundary conditions in total variation, and a Hilbert-space device of \cite{JNY26} turns this into an operator-norm bound.
Uniqueness, purity, the kernel and clustering follow (Theorem~\ref{thm:G3}).

\paragraph{What is not claimed.} Nothing about a spectral gap, either in finite volume or for the GNS Hamiltonian; nothing about
stability of a gap under perturbations. What this paper and the preprint \cite{Class} would give together can be said in one sentence. For $G$ as in
Theorem~\ref{thm:main} that is also bipartite of girth at least six, a subclass that contains the honeycomb lattice and the srs net, hence the kagome and hyperkagome lattices, the preprint \cite{Class} claims that
the GNS Hamiltonian of every frustration-free state has spectrum in $\{0\}\cup[\Delta_*,\infty)$ with a constant $\Delta_*>0$ (about
$0.005$); if that claim holds, then by Theorem~\ref{thm:main} the model has on this subclass a single frustration-free state whose GNS
Hamiltonian has a simple eigenvalue $0$ with a gap of at least $\Delta_*$ above it. This is a consequence of the two results taken together and
is not a theorem of this paper: \cite{Class} is computer-assisted, not refereed, and no person has checked it. The constant $K(H)$ is not explicit (it contains $d_0(H)$), so the results here do not by
themselves give local topological quantum order in the quantitative sense of \cite{JNY26}. A statement with an explicit prefactor
linear in the size of the cut, and the comparison with stability theorems, are reported in Section~\ref{sec:further} as further
results that have \emph{not} been checked independently.

\paragraph{How to read this paper.} Sections~\ref{sec:setting}--\ref{sec:bridge} are the complete proof. Every step is either a
written argument or one of the finite checks listed in Section~\ref{sec:checks}, which are exact computations in rational
arithmetic with stated programs and certificates. Section~\ref{sec:constants} collects the constants. Section~\ref{sec:relations} places the argument next to neighbouring methods. Section~\ref{sec:how} says
how the proof was produced and what has and has not been checked, and by whom.

\section{Setting}\label{sec:setting}

\subsection{Graphs and volumes}
$G$ is a connected simple graph in which every vertex has degree 3, finite or infinite (the main theorem takes $G$ infinite).
The \emph{sites} are the edges of $G$; two distinct sites are \emph{bonded} if they share a vertex. For a vertex $v$ let $T(v)$ be the
three sites at $v$. Since $G$ is simple, two distinct sites share at most one vertex, so every bond lies in exactly one triangle
$T(v)$, and $L(G)$ is a connected simple graph of degree 4. Graph distance $d_G$ is taken in $G$; $B_k(H)=\{v:d_G(v,H)\le k\}$.

For a finite $\Lambda\subset V(G)$: $I(\Lambda)$ is the set of sites with both ends in $\Lambda$ (interior); $\partial\Lambda$ the set of
sites with exactly one end in $\Lambda$ (pinned); $X(\Lambda)=I(\Lambda)\cup\partial\Lambda$. The \emph{volume} attached to
$\Lambda$ has site set $X(\Lambda)$ and bond set
\[E_\Lambda=\{\text{bonds of } T(v),\ v\in\Lambda\}\setminus\{\text{the bond between two pinned sites at the same } v\in\Lambda\}.\]
It is a subgraph of $L(G)$, in general not induced: besides the omitted bonds, two pinned sites may share their outer vertex
$c\notin\Lambda$, and that bond (in $T(c)$) is not in $E_\Lambda$. In $E_\Lambda$ an interior site has degree 4 and a pinned site
degree 0, 1 or 2.

\subsection{Spin 2, bonds, states}
$\dd n$ is the rotation-invariant probability measure on $\Sph$. For $n=(\sin\theta\cos\phi,\sin\theta\sin\phi,\cos\theta)$ put
$\zeta(n)=(\cos\tfrac\theta2 e^{i\phi/2},\sin\tfrac\theta2 e^{-i\phi/2})\in\C^2$. As in \cite[eq.~(2.1)]{JNY26}, $V_j$ is the space of
homogeneous polynomials of degree $2j$ in a spinor $(u,v)$ with inner product $\langle P,Q\rangle=\int\overline{P(\zeta(n))}Q(\zeta(n))\,\dd n$
(the integrand does not depend on the phase of $\zeta$, since $P$ and $Q$ have the same degree). The spin operators are
$S^z=\tfrac12(u\partial_u-v\partial_v)$, $S^+=u\partial_v$, $S^-=v\partial_u$ (with the opposite sign convention in \cite{JNY26};
nothing below depends on it). Each site carries $V_2$; for a finite set $X$ of sites, $\cA_X=B(V_2^{\otimes X})$, with the product
inner product (one unit vector $n_x$ per site); $\cA$ is the quasi-local algebra, the norm closure of $\cA_{\rm loc}=\bigcup_X\cA_X$.
For a bond $b=\{x,y\}$, $P_b\in\cA_{\{x,y\}}$ is the orthogonal projection onto total spin 4 in $V_2\otimes V_2$.
A state $\omega$ on $\cA$ is \emph{frustration-free} (FF) if $\omega(P_b)=0$ for every bond. The derivation is
$\delta(A)=\sum_b[P_b,A]$ (a finite sum for local $A$).

\subsection{Symbols and the singlet identity}
\begin{definition}\label{def:symbol}
For bounded measurable $f$ on $(\Sph)^X$ let $T_f\in\cA_X$ be defined by
$\langle\Phi,T_f\Psi\rangle=\int f(n)\,\overline{\Phi(\zeta(n))}\Psi(\zeta(n))\,\dd n$. A \emph{symbol} of $A\in\cA_X$ is a bounded
measurable $a_A$, depending only on the sites of $\operatorname{supp}A$, with $T_{a_A}=A$.
\end{definition}

\begin{lemma}[symbols]\label{lem:symbols}
(i) $T_1=1$ and $T_{f\otimes g}=T_f\otimes T_g$ for functions of disjoint sets of sites.
(ii) Every $A\in\cA_X$ has a symbol (which may be taken polynomial).
(iii) For unit vectors, $|u_xv_y-v_xu_y|^2=\tfrac12(1-n_x\cdot n_y)$ at $(u_x,v_x)=\zeta(n_x)$, $(u_y,v_y)=\zeta(n_y)$.
\end{lemma}
\begin{proof}
(i) is the product form of the integral. (ii) By (i) it suffices to treat one site. Let $e_n\in V_2$ be the vector with
$\langle e_n,\Psi\rangle=\Psi(\zeta(n))$ (it exists, $V_2$ being finite-dimensional, and is defined up to a phase). Then
$T_f=\int f(n)\,|e_n\rangle\langle e_n|\,\dd n$. If $B\in B(V_2)$ is Hilbert--Schmidt orthogonal to every $T_f$, then
$\int f(n)\langle e_n,B^*e_n\rangle\dd n=0$ for all $f$, so $\langle e_n,Be_n\rangle=0$ for all $n$. Let $\varphi_j=u^jv^{4-j}$ ($j=0,\dots,4$); these are orthogonal with norms $g_j>0$, and $e_n=\sum_j\overline{\varphi_j(\zeta(n))}\varphi_j/g_j$, so $\langle e_n,Be_n\rangle=F(\zeta(n))$ with $F(a)=\sum_{j,k}\beta_{jk}\varphi_j(a)\overline{\varphi_k(a)}$, $\beta_{jk}=\langle\varphi_j,B\varphi_k\rangle/(g_jg_k)$. $F(\lambda a)=|\lambda|^8F(a)$, and every nonzero $a\in\C^2$ is $\lambda\zeta(n)$ for some $\lambda\in\C$, $n\in\Sph$; so $F$ vanishes on $\C^2$. The functions $\varphi_j(a)\overline{\varphi_k(a)}$ are distinct monomials in $(a,\bar a)$, hence linearly independent, so all $\beta_{jk}=0$ and $B=0$. Thus $\{T_f\}$ spans $B(V_2)$, and since $T_f$ depends linearly on $f$, every $A$ is a $T_f$; taking $f$ in the span of
finitely many polynomials gives a polynomial symbol. (iii) For spinors $\zeta_x,\zeta_y$ and $n(\zeta)=(2\operatorname{Re}u\bar v,
2\operatorname{Im}u\bar v,|u|^2-|v|^2)$, Lagrange's identity gives $|u_xv_y-v_xu_y|^2=\tfrac12(|\zeta_x|^2|\zeta_y|^2-n(\zeta_x)\cdot n(\zeta_y))$,
and $n(\zeta(n))=n$, $|\zeta(n)|=1$.
\end{proof}
The symbol representation is due to Arovas, Auerbach and Haldane \cite{AAH88}; see \cite[eq.~(2.8)]{JNY26} and \cite[Lemma~2.2]{Cactus}.
Symbols are not unique; nothing below depends on the choice. $\nrm A\le\sup|a_A|$, and the two are not uniformly equivalent as
supports grow; all bounds below are in the operator norm $\nrm A$.

\begin{theorem}[ground space of a finite volume; Kennedy--Lieb--Tasaki]\label{thm:KLT}
Let $E$ be a finite set of bonds of $L(G)$, $X$ a finite set of sites containing the sites of the bonds of $E$, and
$H_E=\sum_{b\in E}P_b$ on $V_2^{\otimes X}$. Then
\[\ker H_E=\Big\{\Psi(f)=f\prod_{\{x,y\}\in E}(u_xv_y-v_xu_y)\Big\},\]
$f$ ranging over the polynomials homogeneous of degree $4-\deg_E(x)$ in the spinor of each site $x\in X$.
\end{theorem}
This is \cite[Theorem~2.1]{JNY26}, stated there for any finite subgraph of any simple connected graph and attributed to
\cite{KLT88}. For completeness: on $V_2\otimes V_2$, multiplication by $\Delta_{xy}=u_xv_y-v_xu_y$ maps $V_{3/2}\otimes V_{3/2}$
(dimension 16) injectively into $V_2\otimes V_2$ (the polynomial ring is a domain) and intertwines the $SU(2)$ actions ($\Delta_{xy}$ is invariant); since $V_{3/2}\otimes V_{3/2}$ contains only total spins $0,\dots,3$, the image has no spin-4 component; since the spin-$\le3$ part has dimension $25-9=16$, the image is
$\ker P_{xy}$. Hence $\Psi\in\ker P_b$ iff $\Delta_b$ divides $\Psi$ as a polynomial. The $\Delta_b$, $b\in E$, are irreducible (a
quadratic form of rank 4 is not a product of two linear forms) and pairwise non-associate, so in the polynomial ring (a unique
factorisation domain) $\Psi\in\ker H_E=\bigcap_b\ker P_b$ iff $\prod_b\Delta_b$ divides $\Psi$; the degree count gives the degrees of $f$.
Note that $f$ is an arbitrary element of the tensor product over the sites: boundary vectors entangled across sites are included.

\section{The classical representation}\label{sec:classical}

For a vertex $v$ and unit vectors $n=(n_x)$ put $w_v(n)=\prod_{\{x,y\}\subset T(v)}(1-n_x\cdot n_y)$. For finite $\Lambda$ and
$\eta\in(\Sph)^{\partial\Lambda}$, $w_v^\eta$ is $w_v$ with the pinned sites set to $\eta$ and the factor between two pinned sites of $T(v)$
omitted; thus $\prod_{v\in\Lambda}w_v^\eta=\prod_{\{x,y\}\in E_\Lambda}(1-n_x\cdot n_y)$ with $n=\eta$ on $\partial\Lambda$. Define
\[Z_\Lambda(\eta)=\int\prod_{v\in\Lambda}w_v^\eta\,\dd n_{I(\Lambda)},\qquad
\mu^\eta_\Lambda(f)=Z_\Lambda(\eta)^{-1}\int f\prod_{v\in\Lambda}w_v^\eta\,\dd n_{I(\Lambda)}.\]

\begin{lemma}[positivity]\label{lem:P0}
Let $F$ be a finite product of factors $1-a\cdot b$ ($a,b$ unit vectors), each containing at least one integrated variable. Then
$\int F>0$. In particular $Z_\Lambda(\eta)>0$ for every $\eta$.
\end{lemma}
\begin{proof}
$1-a\cdot b=0$ only where $a=b$. As a function of the integrated variables, $F$ vanishes only on the finite union of the sets
where an integrated variable equals a fixed vector or another integrated variable; these are closed with empty interior. So $F>0$
on a nonempty open set and $\int F>0$. In $\prod_vw_v^\eta$ every factor contains an interior spin, since pinned--pinned factors are omitted.
\end{proof}

\begin{theorem}[reduction]\label{thm:G1}
Let $\Lambda\subset V(G)$ be finite and $\varrho$ a state on $\cA_{X(\Lambda)}$ with $\varrho(P_b)=0$ for all $b\in E_\Lambda$ (for
example the restriction of an FF state). There is a probability measure $\nu$ on $(\Sph)^{\partial\Lambda}$ such that for every
$A\in\cA_{I(\Lambda)}$ and every symbol $a_A$ of $A$,
\[\varrho(A)=\int\nu(\dd\eta)\,\mu^\eta_\Lambda(a_A).\]
\end{theorem}
\begin{proof}
Let $D$ be the density matrix of $\varrho$ and $H_E=\sum_{b\in E_\Lambda}P_b$. $\tr(DP_b)=\nrm{P_bD^{1/2}}_2^2=0$, so
$\operatorname{ran}D\subset\ker H_E$. By Theorem~\ref{thm:KLT}, $D=\sum_i\lambda_i|\Psi(f_i)\rangle\langle\Psi(f_i)|$, $\lambda_i\ge0$, where
$f_i$ has degree $0$ in each interior site (degree 4 in $E_\Lambda$) and degree $4-\deg_{E_\Lambda}(x)$ in each pinned site $x$. By
Lemma~\ref{lem:symbols},
\[\langle\Psi(f_i),A\Psi(f_i)\rangle=\int a_A(n)\,2^{-|E_\Lambda|}\prod_{\{x,y\}\in E_\Lambda}(1-n_x\cdot n_y)\,|f_i(\zeta(n_{\partial\Lambda}))|^2\,\dd n.\]
The product equals $\prod_{v\in\Lambda}w_v^\eta$ with $\eta=n_{\partial\Lambda}$; $a_A$ depends on interior spins only and $|f_i|^2$ on pinned
spins only. Integrating the interior spins first (Fubini; polynomial integrands),
$\langle\Psi(f_i),A\Psi(f_i)\rangle=2^{-|E_\Lambda|}\int\dd\eta\,|f_i(\zeta(\eta))|^2Z_\Lambda(\eta)\,\mu^\eta_\Lambda(a_A)$. Put
$\nu(\dd\eta)=2^{-|E_\Lambda|}\sum_i\lambda_i|f_i(\zeta(\eta))|^2Z_\Lambda(\eta)\,\dd\eta\ge0$; $A=1$ gives total mass $\varrho(1)=1$.
\end{proof}
\begin{remark}
This is the argument of \cite[Proposition~4.1]{Cactus} with a ball of the tree replaced by an arbitrary finite vertex set. It is
the bulk--boundary map of \cite[Lemma~2.2]{JNY26} for the pair (volume, $\operatorname{supp}A$): the volume satisfies their
hypotheses (i) $\operatorname{supp}A\subset I(\Lambda)$ and (ii) no bond of $E_\Lambda$ joins two pinned sites, which is why pinned--pinned bonds are
omitted. That lemma is stated for an infinite ambient graph; the direct proof above does not need it (the blind check of this step
noted this qualification).
\end{remark}

\section{Instances and messages}\label{sec:messages}

\subsection{Definitions}
\begin{definition}
An \emph{instance} $I$ is a finite set $S\subset V(G)$ in which every edge of $G$ with exactly one end in $S$ (a \emph{stub}) is
marked as the \emph{root} (exactly one stub), \emph{pinned} at a unit vector, or \emph{free}. Edges with both ends in $S$ are
\emph{internal}. Its \emph{root function} is
\[Z_I(s)=\int\prod_{v\in S}w_v\]
with the root spin equal to $s$, pinned spins at their values, free and internal spins integrated against $\dd n$, and the factor
between two pinned stubs at the same vertex omitted. Its \emph{message} is $m_I=Z_I/\int Z_I(s)\,\dd s$.
\end{definition}
By Lemma~\ref{lem:P0} (every remaining factor contains an integrated spin, the root spin included) the normalisation is positive.
The root spin occurs only in the weight of the root vertex $r$, with degree $\le2$, so $m_I$ is a polynomial of degree $\le2$ on
$\Sph$, $m_I\ge0$, $\int m_I=1$. For a pin configuration $\tau$, $Z_I(s;\tau)$ is a polynomial in $s$ and the pins and its
normalisation is a positive polynomial in the pins, so $m_\tau$ is a smooth function of $(s,\tau)\in\Sph\times(\Sph)^{\rm pins}$.
Note that the omission of pin--pin factors depends on the marking, not on the values: coincident pins cause no singularity.

Let $\ell(x,y)(s)=(1-s\cdot x)(1-s\cdot y)/(1+x\cdot y/3)$ (\emph{normalised leaf pair}); $\int(1-s\cdot x)(1-s\cdot y)\dd s=1+x\cdot y/3$.

\begin{lemma}\label{lem:leafmix}
Every message is a mixture (a probability measure) of normalised leaf pairs.
\end{lemma}
\begin{proof}
At the root vertex $r$, with $x,y$ the spins of its two other legs, $Z_I(s)=\int(1-s\cdot x)(1-s\cdot y)\,R\,$, where $R\ge0$ collects
all other factors (including $1-x\cdot y$ unless both legs are pinned) and does not depend on $s$. Writing
$(1-s\cdot x)(1-s\cdot y)=(1+x\cdot y/3)\ell(x,y)(s)$ and normalising gives the mixture.
\end{proof}

\subsection{The projector $P(n)$ and the hull $\Mo$}
For $n\in\Sph$ put $P(n)=\tfrac12(1-nn^T+n\cdot S)$ on $\C^3$, $(S_k)_{ab}=-i\eps_{kab}$, so $(n\cdot S)v=i\,n\times v$. $P(n)n=0$, and on the
plane $n^\perp$ (complexified) $P(n)=\tfrac12(1+in\times)$ with $(in\times)^2=1$ there; so $P(n)$ is a rank-one orthogonal projector,
$\tr P(n)=1$, $\int P(n)\dd n=\tfrac13 1$, and $P(Rn)=RP(n)R^T$ for $R\in SO(3)$.

\begin{lemma}\label{lem:leafP}
For unit $x,y$ there is a unit $\phi\in\C^3$ with $\ell(x,y)(n)=3\,\phi^*P(n)\phi$ for all $n\in\Sph$. Hence every message lies in
\[\Mo=\{M(n)=3\tr(\sigma P(n)) : \sigma\ge0,\ \tr\sigma=1\},\]
a compact convex subset of the 9-dimensional space of quadratic polynomials. Also $1\in\Mo$ ($\sigma=\tfrac13 1$).
\end{lemma}
\begin{proof}
For $\phi=a+ib$ ($a,b$ real), $\phi^*(n\cdot S)\phi=2n\cdot(a\times b)$ and $|n\cdot\phi|^2=(n\cdot a)^2+(n\cdot b)^2$. Take $\phi=Ae_1+iBe_2$ with
$A\ge B\ge0$, $A^2+B^2=1$, $r=B/A\in[0,1]$, and $p_\pm=\pm\sqrt{1-r^2}\,e_1-re_3$. Then $3\phi^*P(n)\phi=\tfrac32(1-A^2n_1^2-B^2n_2^2+2ABn_3)$, and
$1+p_+\cdot p_-/3=\tfrac23(1+r^2)$, $(1-n\cdot p_+)(1-n\cdot p_-)=(1+rn_3)^2-(1-r^2)n_1^2$; using $A^2=1/(1+r^2)$ and $n_1^2+n_2^2+n_3^2=1$ one finds
$\ell(p_+,p_-)(n)=3\phi^*P(n)\phi$. Since $p_+\cdot p_-=2r^2-1$ takes every value in $[-1,1]$, any pair $(x,y)$ equals $(Rp_+,Rp_-)$ for some
$r$ and some rotation $R$, and $\ell(Rp_+,Rp_-)(n)=\ell(p_+,p_-)(R^Tn)=3(R\phi)^*P(n)(R\phi)$. Mixtures of leaf pairs are then
$3\tr(\sigma P)$ with $\sigma$ a mixture of the $|\phi\rangle\langle\phi|$ (Lemma~\ref{lem:leafmix}).
\end{proof}
(The identity was checked symbolically in this session as well; the converse, that every $3\tr(\sigma P)$ is a mixture of leaf pairs,
holds by the same formula but is not needed.)

\begin{lemma}[messages are at most 3]\label{lem:le3}
For unit $a,b,s$: $\ell(a,b)(s)\le3$. Hence $0\le M\le3$ for every message $M$, and $\int d^2\,\dd s\le3\nrm{d}_M^2$ for every function $d$
vanishing where $M=0$, where $\nrm d_M^2:=\int_{\{M>0\}}d^2/M\,\dd s\in[0,\infty]$.
\end{lemma}
\begin{proof}
By the arithmetic--geometric mean inequality, $(1-s\cdot a)(1-s\cdot b)\le((2-s\cdot(a+b))/2)^2\le(1+r)^2$ with $r=|a+b|/2=\sqrt{(1+a\cdot b)/2}\in[0,1]$,
and $1+a\cdot b/3=\tfrac23(1+r^2)$. So $\ell\le3(1+r)^2/(2(1+r^2))\le3$ since $(1+r)^2\le2(1+r^2)$. Mixtures keep the bound. Finally
$\int d^2=\int_{M>0}(d^2/M)M\le3\nrm d_M^2$.
\end{proof}

\subsection{The recursion at the root}\label{sec:recursion}
Let $r$ be the root vertex of $I$ and $s$ the root spin. Each of the two other legs of $r$ is a pinned stub, a free stub, or an internal
edge to a vertex $a\in S$ (a \emph{child}). Write $w(s,n_1,n_2)=(1-s\cdot n_1)(1-s\cdot n_2)(1-n_1\cdot n_2)$ and
$W(n_1,n_2)=\int w\,\dd s=(1-t)(1+t/3)$, $t=n_1\cdot n_2$. There are six cases:
\begin{enumerate}
\item two pins $\xi,\eta$: $m=\ell(\xi,\eta)$;
\item pin $\xi$ and free: $m(s)=\int w(s,\xi,n)\dd n/\int W(\xi,n)\dd n$;
\item two free: $m=1$;
\item pin $\xi$ and child: $m=U/Z$, $U(s)=\int w(s,\xi,n)M(n)\dd n$, $Z=\int U$, where $M$ is the message of the \emph{child instance}
$I-r$ (vertex set $S\setminus\{r\}$, the edge $ra$ as root stub, the other stubs as in $I$);
\item free and child: case 4 with the free spin integrated, i.e.\ the two-child form below with $J=1\otimes M$;
\item two children $a\ne b$: $m=U/Z'$ with $U(s)=\iint w(s,n_1,n_2)J(n_1,n_2)\dd n_1\dd n_2$, $Z'=\int U$, where $J$ is the normalised
two-rooted root function of $I-r$ (roots $ra$, $rb$).
\end{enumerate}
(Case 4 uses $1-\xi\cdot n$, since $\xi$ is pinned and $n$ is not.) In case 6 define, for $n\in\Sph$, $B_n$ as the message of the
instance $I-r$ rooted at $rb$ with $ra$ \emph{pinned at} $n$, and $A(n_1)=\int J(n_1,n_2)\dd n_2$; $A$ is the message of $I-r$ rooted at
$ra$ with $rb$ free.

\begin{lemma}[cutting identity]\label{lem:cut}
In case 6, $J(n,\cdot)=A(n)B_n$ for every $n\in\Sph$.
\end{lemma}
\begin{proof}
Let $F_J(n_1,n_2)$ be the unnormalised two-rooted root function. The only factors that contain $n_1$ and that the instance defining
$B_{n_1}$ omits are $1-n_1\cdot p$ for pinned stubs $p$ at $a$ (they become pin--pin factors). So $F_J(n,n_2)=q(n)Z_{B_n}(n_2)$ with
$q(n)=\prod_p(1-n\cdot p)\ge0$, and $\int Z_{B_n}>0$ by Lemma~\ref{lem:P0}. Normalising, $A(n)=q(n)\int Z_{B_n}/\iint F_J$ and
$J(n,n_2)=A(n)\,Z_{B_n}(n_2)/\int Z_{B_n}=A(n)B_n(n_2)$, including where $q(n)=0$.
\end{proof}

\begin{lemma}[separability]\label{lem:sep}
In cases 5 and 6, $J(n_1,n_2)=9\tr(\varrho\,P(n_1)\otimes P(n_2))$ for a density matrix $\varrho$ on $\C^3\otimes\C^3$.
\end{lemma}
\begin{proof}
Case 5: $J=1\otimes M$, and $1=3\tr(\tfrac13P)$, $M=3\tr(\sigma P)$; take $\varrho=\tfrac13 1\otimes\sigma$ (ordered as the legs). Case 6: $a\ne b$
(no multiple edges) and $n_1$ occurs only in $w_a$, $n_2$ only in $w_b$. With $x,y$ the spins of the other two legs of $a$ and $z,t$
those of $b$ (possibly shared, e.g.\ if $ab$ is an edge, or pinned), for fixed values of all spins other than $n_1,n_2$ the
unnormalised $F_J$ is $(1-n_1\cdot x)(1-n_1\cdot y)(1-n_2\cdot z)(1-n_2\cdot t)$ times a nonnegative weight independent of $n_1,n_2$. Writing each
pair as $(1+\cdot/3)\ell$ and normalising (Lemma~\ref{lem:P0}), $J$ is a probability mixture of $\ell(x,y)\otimes\ell(z,t)$, and by
Lemma~\ref{lem:leafP} each is $9\tr((|\phi\rangle\langle\phi|\otimes|\phi'\rangle\langle\phi'|)P\otimes P)$. Cycles through $a$ and $b$ and
disconnected remainders are allowed.
\end{proof}

\subsection{Chi-square norms and the two step constants}
For a message $M$ and a function $d$, $\nrm d_M^2=\int_{\{M>0\}}d^2/M$. For the steps of the recursion we use the following.

\emph{Two-child step.} Let $J\ge0$ be a polynomial of degree $\le2$ in each of $n_1,n_2$ with $\iint J=1$; $p=J\,\dd n_1\dd n_2$;
$U(s)=\E_p[w(s,\cdot)]$, $Z'=\E_pW$, $m=U/Z'$; $\Pi$ the law of $(s,n_1,n_2)$ with density $wJ/Z'$ (its $s$-marginal is $m$). Define
\[\kappa(J)^2=\sup\Big\{\Var_\Pi(\E_\Pi[h\,|\,s])/\E_p[h^2]\ :\ h\in L^2(p),\ \E_ph=0,\ h\ne0\Big\}.\]
\emph{Pin-and-child step.} For a unit $\xi$ and $M\in\Mo$: $w_\xi(s,n)=w(s,\xi,n)$, $U(s)=\int w_\xi(s,n)M(n)\dd n$, $Z=\int U$, $m=U/Z$,
$\Pi$ the law of $(s,n)$ with density $w_\xi M/Z$, and
\[q_P(\xi,M)^2=\sup\Big\{\Var_\Pi(\E_\Pi[h\,|\,s])/\E_M[h^2]\ :\ h\in L^2(M\dd n),\ \E_Mh=0,\ h\ne0\Big\}.\]
These are the squared norms of the operators $h\mapsto\E_\Pi[h|s]-\E_\Pi h$ from the centred subspace of $L^2(p)$ (resp.\
$L^2(M)$) to $L^2(m)$. Their meaning: if $J$ (resp.\ $M$) moves with velocity $\dot J=gJ$ (resp.\ $\dot M=gM$), $g$ centred and square integrable,
then $\dot U(s)=\E_p[gw_s]$ and $\dot m/m=\E_\Pi[g|s]-\E_\Pi g$, so $\nrm{\dot m}_m^2=\Var_\Pi(\E_\Pi[g|s])$ (Section~\ref{sec:contraction}).

\section{The two-child step}\label{sec:K}

Throughout this section $Y_0,\dots,Y_8$ are the real orthonormal harmonics of degree $\le2$ for $\dd n$:
$1,\ \sqrt3x,\ \sqrt3y,\ \sqrt3z,\ \sqrt{15}xy,\ \sqrt{15}yz,\ \sqrt{15}xz,\ \tfrac{\sqrt{15}}2(x^2-y^2),\ \tfrac{\sqrt5}2(3z^2-1)$; $e_0=(1,0,\dots,0)$.
$\Phi_i(n_1,n_2)=\int w(s,n_1,n_2)Y_i(s)\dd s$, so $w(s,n_1,n_2)=\sum_i\Phi_i(n_1,n_2)Y_i(s)$ and $\Phi_0=W$. For a polynomial $A(n_1,n_2)$ let
\[\OP(A)=9\iint A(n_1,n_2)\,P(n_1)\otimes P(n_2)\,\dd n_1\dd n_2\quad(9\times9\ \text{Hermitian}).\]
For a density matrix $\varrho$ on $\C^3\otimes\C^3$ put $J_\varrho=9\tr(\varrho P\otimes P)\ge0$; $\iint J_\varrho=1$ and
\begin{equation}\label{eq:OP}\iint A\,J_\varrho=\tr(\varrho\,\OP(A)).\end{equation}
For real $\psi\in L^2(\Sph)$: $\hat\psi_i=\int\psi Y_i$; $F_\psi(n_1,n_2)=\int\psi(s)w(s,n_1,n_2)\dd s=\sum_i\hat\psi_i\Phi_i$;
\[N(\psi,\varrho)=\iint J_\varrho F_\psi^2,\quad d(\psi,\varrho)=\iint J_\varrho F_{\psi^2},\quad b(\psi,\varrho)=\iint J_\varrho F_\psi,\quad Z'(\varrho)=\iint J_\varrho W.\]
$K(s)=\OP(w(s,\cdot,\cdot))=\sum_iY_i(s)\OP(\Phi_i)$, a $9\times9$ Hermitian matrix polynomial of degree 2 in $s$; $U(s)=\tr(\varrho K(s))$.

\begin{lemma}[linearity]\label{lem:K1}
(a) $N(\psi,\varrho)=\sum_{ij}\hat\psi_i\hat\psi_j\tr(\varrho\OP(\Phi_i\Phi_j))$, $b(\psi,\varrho)=\sum_i\hat\psi_i\tr(\varrho\OP(\Phi_i))$,
$d(\psi,\varrho)=\int\psi(s)^2\tr(\varrho K(s))\dd s=\int\psi^2U$. (b) $K(s)\ge0$ for every unit $s$.
\end{lemma}
\begin{proof}
(a) Expand $F_\psi$ and use \eqref{eq:OP}; for $d$ exchange the integrals (Fubini; the integrand is a polynomial times $\psi^2$).
(b) $w\ge0$ and $P(n_1)\otimes P(n_2)\ge0$.
\end{proof}

\begin{lemma}[$Z'\ge18/25$]\label{lem:K2}
$\OP(W)$ has spectrum $\{18/25\ (\times5),\ 16/15\ (\times3),\ 6/5\ (\times1)\}$. Hence $18/25\le Z'(\varrho)=\tr(\varrho\OP(W))\le6/5$.
\end{lemma}
\begin{proof}
Finite check~\ref{fc:E1}: $(\OP(W)-\tfrac{18}{25})(\OP(W)-\tfrac{16}{15})(\OP(W)-\tfrac65)=0$ and $\tr\OP(W)=8$. A Hermitian matrix annihilated by a
split polynomial has its eigenvalues among the roots. By hand: with $L=\sum_kS_k\otimes S_k$, sphere moments give
$\OP(W)=(68-13L-L^2)/75$, and $L=-2,-1,1$ on total spin $0,1,2$ (multiplicities $1,3,5$); this computation was done independently by
the blind checker.
\end{proof}

\begin{lemma}[polynomial inverse]\label{lem:K3}
For every unit $s$, $K(s)$ is positive definite and $K(s)^{-1}=X_4(s)+iY_3(s)$, where $X_4$ (resp.\ $Y_3$) is a homogeneous quartic (resp.\
cubic) polynomial in $s$ with real symmetric (resp.\ antisymmetric) rational $9\times9$ coefficients.
\end{lemma}
\begin{proof}
Write $K=K_2+iK_1$ with $K_2=\operatorname{Re}K$ homogenised to degree 2 with $|s|^2$ and $K_1=\operatorname{Im}K$ (linear). Finite
check~\ref{fc:E2}: the identities $K_2X_4-|s|^2K_1Y_3=|s|^6\,1$ and $K_2Y_3+K_1X_4=0$ hold in $\Q[x,y,z]^{9\times9}$. At $|s|=1$ they give
$K(X_4+iY_3)=1$. The coefficients were found by exact inversion at 15 rational points of the sphere and interpolation; the identities are
then verified by exact polynomial arithmetic, which proves them independently of how the coefficients were found. With
Lemma~\ref{lem:K1}(b), $K(s)$ is invertible and positive semidefinite, hence positive definite.
\end{proof}

Let $\Kinv(s)=K(s)^{-1}$, and for square-integrable $\Psi:\Sph\to\C^9$ let $\zeta_i=\int Y_i\Psi\in\C^9$, $\zeta=(\zeta_i)\in\C^{81}$,
\[D(\Psi)=\int\langle\Psi(s),K(s)\Psi(s)\rangle\dd s,\qquad \Gcal=\int Y(s)Y(s)^T\otimes\Kinv(s)\,\dd s\quad(81\times81\text{ Hermitian}).\]

\begin{lemma}[completed square]\label{lem:K4}
For every $\eta\in\C^{81}$: $D(\Psi)\ge2\operatorname{Re}\langle\zeta,\eta\rangle-\langle\eta,\Gcal\eta\rangle$.
\end{lemma}
\begin{proof}
Put $e(s)=\sum_iY_i(s)\eta_i$. By Lemma~\ref{lem:K3},
$0\le\int\langle\Psi-K^{-1}e,K(\Psi-K^{-1}e)\rangle=D(\Psi)-2\operatorname{Re}\int\langle\Psi,e\rangle+\int\langle e,K^{-1}e\rangle
=D(\Psi)-2\operatorname{Re}\langle\zeta,\eta\rangle+\langle\eta,\Gcal\eta\rangle$ ($Y_i$ real; $K^{-1}$ is bounded on the sphere).
\end{proof}

Let $C_N$ be the $81\times81$ Hermitian matrix with $9\times9$ blocks $(C_N)_{ij}=\OP(\Phi_i\Phi_j)$, $C_1$ the one with blocks
$(C_1)_{00}=\OP(\Phi_0)$, $(C_1)_{0i}=(C_1)_{i0}=\tfrac12\OP(\Phi_i)$ ($i\ge1$), zero otherwise, and $C=C_N-C_1$.
For $\Psi=\psi\phi$ with $\psi$ real in $L^2$, $\phi\in\C^9$ a unit vector and $\varrho=|\phi\rangle\langle\phi|$: $\zeta_i=\hat\psi_i\phi$ and, by
Lemma~\ref{lem:K1},
\begin{equation}\label{eq:51}\langle\zeta,C_N\zeta\rangle=N(\psi,\varrho),\qquad \langle\zeta,C_1\zeta\rangle=\hat\psi_0\,b(\psi,\varrho),\qquad D(\Psi)=d(\psi,\varrho).\end{equation}
(For the middle identity: $\langle\zeta,C_1\zeta\rangle=\operatorname{Re}\langle\zeta_0,\sum_{i\ge0}\OP(\Phi_i)\zeta_i\rangle$ since the blocks are Hermitian; the
$00$ block is full, the off-diagonal ones are halved.)

\begin{lemma}[the finite check]\label{lem:K6}
$\Gcal$ is positive definite and $S:=\tfrac13\Gcal-\Gcal C\Gcal$ is positive definite.
\end{lemma}
\begin{proof}
Finite check~\ref{fc:E4} (one $81\times81$ rational matrix each, after a rational congruence that makes them real; exact $LDL^T$ with all
pivots positive, and multiplied-out certificates).
\end{proof}

\begin{theorem}[Theorem K]\label{thm:K}
(a) For every square-integrable $\Psi:\Sph\to\C^9$: $\langle\zeta,C\zeta\rangle\le\tfrac13D(\Psi)$.
(b) For every density matrix $\varrho$ on $\C^3\otimes\C^3$ and every real $\psi\in L^2(\Sph)$:
\[N(\psi,\varrho)\le\tfrac13\,d(\psi,\varrho)+\hat\psi_0\,b(\psi,\varrho).\]
(c) For every such $\varrho$: $\kappa(J_\varrho)^2\le1/(3Z'(\varrho))\le25/54$. In particular, by Lemma~\ref{lem:sep}, $\sqrt2\,\kappa(J)\le5\sqrt3/9$ for
every joint weight $J$ arising in cases 5 and 6 of Section~\ref{sec:recursion}.
\end{theorem}
\begin{proof}
(a) $\Gcal$ is invertible (Lemma~\ref{lem:K6}); put $\eta=\Gcal^{-1}\zeta$. Lemma~\ref{lem:K4} gives $D(\Psi)\ge\langle\zeta,\Gcal^{-1}\zeta\rangle$. By
congruence, $S>0$ gives $C<\tfrac13\Gcal^{-1}$, so $\langle\zeta,C\zeta\rangle\le\tfrac13\langle\zeta,\Gcal^{-1}\zeta\rangle\le\tfrac13D(\Psi)$.
(b) For $\varrho=|\phi\rangle\langle\phi|$ apply (a) to $\Psi=\psi\phi$ and use \eqref{eq:51}. All three terms are linear in $\varrho$ for fixed $\psi$
(Lemma~\ref{lem:K1}), and every density matrix is a convex combination of pure ones.
(c) Let $J=J_\varrho$. Since $K(s)>0$ is continuous on the compact sphere, $U(s)=\tr(\varrho K(s))\ge c>0$, so $m$ is bounded below and
$L^2(m)=L^2(\dd s)$ with equivalent norms. Let $T:h\mapsto\E_\Pi[h|s]-\E_\Pi h$ on the centred subspace of $L^2(p)$, with values in $L^2(m)$;
$\kappa(J)=\nrm T=\nrm{T^*}$. For $\psi\in L^2(m)$, $c=\E_m\psi$ and centred $h$,
\[\langle\psi,Th\rangle_{L^2(m)}=\frac1{Z'}\E_p\Big[h\int\psi(s)w(s,\cdot)\dd s\Big]-\frac c{Z'}\E_p[hW]=\frac1{Z'}\E_p[hF_{\psi-c}],\]
and $\E_pF_{\psi-c}=\int(\psi-c)U=Z'(c-c)=0$, so $T^*\psi=F_{\psi-c}/Z'$. Hence
\[\kappa(J)^2=\sup_\psi\frac{\E_p[F_{\psi-c}^2]}{Z'^2\nrm\psi_m^2}\le\sup_\psi\frac{\E_p[F_{\psi-c}^2]}{Z'^2\Var_m\psi}.\]
Apply (b) to $\psi-c$: there
$b=\E_pF_{\psi-c}=0$ and $d=\int(\psi-c)^2U=Z'\Var_m\psi$, so $\E_p[F^2_{\psi-c}]=N\le\tfrac13Z'\Var_m\psi$, i.e.\ $\kappa^2\le1/(3Z')$. By
Lemma~\ref{lem:K2}, $1/(3Z')\le25/54$, and $\sqrt{2\cdot25/54}=5\sqrt3/9$.
\end{proof}
\begin{remark}
(1) Separability is never used: (c) holds for all positive $\varrho$, a larger set than the separable joint weights. (2) The source
write-up proves (c) through the equivalent formula $\kappa^2=\lambda_{\max}[(G_m-e_0e_0^T)\Gamma]/Z'^2$ ($G_m=\int YY^T/m$, $\Gamma$ the
covariance of $\Phi$ under $p$) and the test function $\psi=(\eta\cdot Y)/m-\eta_0$; the dual argument above is the one used for the
pin step (Theorem~\ref{thm:P}), and the dual form of the two-child step was itself checked by the other model family (a check with the proof shown, not blind: table post \texttt{\#mxjs4vzi-0asobo}, item P3). Both routes rest on (b).
(3) For comparison only (floating point, not used): $\lambda_{\max}(\Gcal^{1/2}C\Gcal^{1/2})=0.325245$, so the certificate has room
($1/3$ against $0.3253$); the largest value of $\kappa^2$ found numerically is $0.3458$, at a two-component ``cat'' weight; this is
numerical evidence, not a proved optimum.
\end{remark}

\section{The pin-and-child step}\label{sec:P}

Fix a unit $\xi$ and $M=3\tr(\sigma P)\in\Mo$. By rotation covariance ($q_P(R\xi,M\circ R^{-1})=q_P(\xi,M)$ and $M\circ R^{-1}\in\Mo$) we take
$\xi=e_z$. Let $\OP_3(A)=3\int A(n)P(n)\dd n$, so $\int AM=\tr(\sigma\OP_3(A))$. For $\psi\in L^2(m)$ put $\tilde\psi(s)=(1-s\cdot\xi)\psi(s)$,
$a_0=\int\tilde\psi$, $a_k=\int\tilde\psi s_k$ ($k=1,2,3$), $\tau(s)=(1,s_x,s_y,s_z)$, $\chi_0(n)=1-\xi\cdot n$, $\chi_k(n)=-(1-\xi\cdot n)n_k$, and
$f_\psi(n)=\int\psi(s)w_\xi(s,n)\dd s$.

\begin{lemma}[dual form]\label{lem:P1}
$q_P(\xi,M)^2=\sup\big\{\int Mf_{\psi-c}^2\big/\big(Z\int(\psi-c)^2U\big)\big\}$ over non-constant $\psi\in L^2(m)$, $c=\E_m\psi$.
\end{lemma}
\begin{proof}
$f_\psi$ is finite: $|f_\psi(n)|\le(\int\psi^2U)^{1/2}(\int w_\xi^2/U)^{1/2}$, and $w_\xi^2/U$ is bounded because $U(s)=(1-s\cdot\xi)\tr(\sigma\Kt(s))$
(Lemma~\ref{lem:P2}(d)) with $\Kt(s)$ uniformly positive (Lemma~\ref{lem:P3}) while $w_\xi^2$ contains $(1-s\cdot\xi)^2$. For centred
$h\in L^2(M)$, $(Th)(s)=\int hMw_\xi\dd n/U(s)-\E_M[hW_\xi]/Z$ with $W_\xi(n)=\int w_\xi\dd s=(1-\xi\cdot n)(1+\xi\cdot n/3)$, and
$\langle\psi,Th\rangle_{L^2(m)}=\E_M[h(f_\psi-cW_\xi)]/Z=\E_M[hf_{\psi-c}]/Z$; the $M$-mean of $f_{\psi-c}$ is $\int(\psi-c)U=0$, so
$T^*\psi=f_{\psi-c}/Z$, $T^*$ kills constants, and $q_P^2=\nrm{T^*}^2$ gives the formula (with $Z\int(\psi-c)^2U=Z^2\Var_m\psi$).
\end{proof}

\begin{lemma}[four moments]\label{lem:P2}
(a) $f_\psi=\sum_{\mu=0}^3a_\mu\chi_\mu$.\par
(b) $N(\psi,\sigma):=\int Mf_\psi^2=\sum_{\mu\nu}a_\mu a_\nu\tr(\sigma\OP_3(\chi_\mu\chi_\nu))$.\par
(c) $b(\psi,\sigma):=\int Mf_\psi=\sum_\mu a_\mu\tr(\sigma\OP_3(\chi_\mu))=Z\,\E_m\psi$.\par
(d) With $\Kt(s)=\OP_3((1-s\cdot n)(1-\xi\cdot n))=\OP_3(\chi_0)+\sum_ks_k\OP_3(\chi_k)$,
\[d(\psi,\sigma):=\int\psi^2U=\int\tilde\psi^2\,\tr(\sigma\Kt(s))/(1-s\cdot\xi)\,\dd s.\]
(e) For $\xi=e_z$ and $s=(x,y,z)$:
\[\Kt(s)=\begin{pmatrix}1+\tfrac{2z}5&\tfrac i2(1+z)&-\tfrac x{10}-\tfrac{iy}2\\ -\tfrac i2(1+z)&1+\tfrac{2z}5&\tfrac{ix}2-\tfrac y{10}\\ -\tfrac x{10}+\tfrac{iy}2&-\tfrac{ix}2-\tfrac y{10}&1+\tfrac z5\end{pmatrix},\]
$\det\Kt(s)=p_3(t):=\tfrac9{250}(t+3)(t^2+2t+5)$ on the sphere, $t=s\cdot\xi$, and
\[\OP_3(W_\xi)=\begin{pmatrix}13/15&i/3&0\\-i/3&13/15&0\\0&0&14/15\end{pmatrix}\]
with spectrum $\{8/15,14/15,6/5\}$. Hence $Z=\tr(\sigma\OP_3(W_\xi))\ge8/15$.
\end{lemma}
\begin{proof}
(a) $w_\xi=(1-s\cdot\xi)(1-\xi\cdot n)(1-s\cdot n)$, so $f_\psi(n)=(1-\xi\cdot n)\int\tilde\psi(s)(1-s\cdot n)\dd s=(1-\xi\cdot n)(a_0-a\cdot n)$.
(b), (c) follow, and $\int Mf_\psi=\iint\psi w_\xi M=\int\psi U$. (d) $U(s)=(1-s\cdot\xi)\int(1-s\cdot n)(1-\xi\cdot n)M(n)\dd n=(1-s\cdot\xi)\tr(\sigma\Kt(s))$.
(e) Finite check~\ref{fc:P1}; also recomputed by hand by the blind checker, and symbolically in this session.
\end{proof}

\begin{lemma}[inverse bound]\label{lem:P3}
(a) $\Kt(s)>0$ for every unit $s$, and $\Kt(s)^{-1}=\operatorname{adj}\Kt(s)/p_3(s\cdot\xi)$ with $\operatorname{adj}\Kt(s)\ge0$ a polynomial matrix of degree 2.
(b) Let $P_m(t)=(1337t^6-48t^5-7370t^4+5720t^3+37862t^2-135871t+185225)/100000$. Then $P_m(t)p_3(t)\ge1$ on $[-1,1]$, hence
$\Kt(s)^{-1}\le P_m(s\cdot\xi)\operatorname{adj}\Kt(s)$.
\end{lemma}
\begin{proof}
(a) $\Kt(s)$ is an integral of positive semidefinite matrices, and $p_3>0$ on $[-1,1]$ ($t+3\ge2$, $t^2+2t+5=(t+1)^2+4\ge4$); a positive
semidefinite matrix with positive determinant is positive definite, and then $\operatorname{adj}=\det\cdot\,\text{inverse}\ge0$.
(b) Finite check~\ref{fc:P3}: $P_mp_3-1$ (degree 9, rational) has no root in $[-1,1]$ (Sturm) and is positive at $0$.
\end{proof}
\begin{remark}
In floating point $P_mp_3-1\le0.0006$ on $[-1,1]$. The source write-up first said that a much cruder $P_m$ would do; that was false and
has been corrected: the matrix inequality of Lemma~\ref{lem:P5} tolerates a uniform enlargement of $P_m$ by a factor of about $1.08$ only,
and fails exactly with $P_m$ doubled (found by the blind checker).
\end{remark}

For measurable $\tilde\Psi:\Sph\to\C^3$ with $D(\tilde\Psi):=\int\langle\tilde\Psi,\Kt\tilde\Psi\rangle/(1-s\cdot\xi)\,\dd s<\infty$ let
$\zeta_\mu=\int\tau_\mu\tilde\Psi\in\C^3$, $\zeta\in\C^{12}$, and
\[\Gup=\int(1-s\cdot\xi)P_m(s\cdot\xi)\,\tau(s)\tau(s)^T\otimes\operatorname{adj}\Kt(s)\,\dd s\quad(12\times12\ \text{Hermitian, polynomial integrand}).\]
\begin{lemma}[completed square]\label{lem:P4}
For every $\eta\in\C^{12}$: $D(\tilde\Psi)\ge2\operatorname{Re}\langle\zeta,\eta\rangle-\langle\eta,\Gup\eta\rangle$.
\end{lemma}
\begin{proof}
$\tilde\Psi$ is square integrable ($\Kt\ge c>0$, $1/(1-s\cdot\xi)\ge1/2$). With $e(s)=\sum_\mu\tau_\mu(s)\eta_\mu$,
$0\le\int\langle\tilde\Psi-(1-t)\Kt^{-1}e,\Kt(\tilde\Psi-(1-t)\Kt^{-1}e)\rangle/(1-t)=D(\tilde\Psi)-2\operatorname{Re}\langle\zeta,\eta\rangle+\int(1-t)\langle e,\Kt^{-1}e\rangle$,
and by Lemma~\ref{lem:P3}(b) the last integral is at most $\langle\eta,\Gup\eta\rangle$.
\end{proof}

Let $C$ be the $12\times12$ Hermitian matrix with $3\times3$ blocks
$C_{\mu\nu}=\OP_3(\chi_\mu\chi_\nu)-\tfrac12(\beta_\mu\OP_3(\chi_\nu)+\beta_\nu\OP_3(\chi_\mu))$, $\beta=(\tfrac32,0,0,\tfrac12)$.
\begin{lemma}[the finite check]\label{lem:P5}
$\Gup>0$ and $S_P:=\tfrac4{15}\Gup-\Gup C\Gup>0$.
\end{lemma}
\begin{proof}
Finite check~\ref{fc:P5} (exact $LDL^T$ of the real $24\times24$ forms $\begin{pmatrix}\operatorname{Re}&-\operatorname{Im}\\ \operatorname{Im}&\operatorname{Re}\end{pmatrix}$, all pivots positive).
\end{proof}

\begin{theorem}[Theorem P]\label{thm:P}
For every unit $\xi$, $M\in\Mo$ and $\psi\in L^2(m)$ (with $\xi=e_z$):
$N(\psi,\sigma)\le\tfrac4{15}d(\psi,\sigma)+(\tfrac32a_0+\tfrac12a_3)\,b(\psi,\sigma)$. Consequently $q_P(\xi,M)^2\le4/(15Z)\le1/2$.
\end{theorem}
\begin{proof}
All three terms are linear in $\sigma$ for fixed $\psi$ (the $a_\mu$ do not depend on $\sigma$), and $d(\psi,\sigma)<\infty$ for each pure
component of $\sigma$ (their weighted sum is $d(\psi,\sigma)$); so let $\sigma=|\phi\rangle\langle\phi|$ and $\tilde\Psi=\tilde\psi\phi$. Then $\zeta_\mu=a_\mu\phi$,
$D(\tilde\Psi)=d$ (Lemma~\ref{lem:P2}(d)) and $\langle\zeta,C\zeta\rangle=N-(\beta\cdot a)b$ (Lemma~\ref{lem:P2}(b),(c)). With $\eta=\Gup^{-1}\zeta$,
Lemma~\ref{lem:P4} gives $D\ge\langle\zeta,\Gup^{-1}\zeta\rangle$ and Lemma~\ref{lem:P5} gives $\langle\zeta,C\zeta\rangle\le\tfrac4{15}\langle\zeta,\Gup^{-1}\zeta\rangle\le\tfrac4{15}D$.
For the consequence apply this to $\psi-c$, $c=\E_m\psi$: $b=Z(\E_m\psi-c)=0$, so $\int Mf_{\psi-c}^2\le\tfrac4{15}\int(\psi-c)^2U$, and
Lemma~\ref{lem:P1} with Lemma~\ref{lem:P2}(e) gives $q_P^2\le\tfrac4{15}/Z\le\tfrac4{15}\cdot\tfrac{15}8=\tfrac12$.
\end{proof}
\begin{remark}
The multiplier $\tfrac32a_0+\tfrac12a_3=\int\psi(s)(1-t)(\tfrac32+\tfrac t2)\dd s$ vanishes at $s=\xi$, where the output message vanishes; the
reformulation through $\tilde\psi$ is what handles that zero. Floating point, for comparison only: $\lambda_{\max}(\Gup^{1/2}C\Gup^{1/2})=0.24675$
against $4/15=0.2667$; the largest $q_P^2$ found numerically is about $0.26$ (not a certified optimum).
\end{remark}

\section{The finite checks: what is computed, how, and how to rerun it}\label{sec:checks}

All quantities are built in exact rational arithmetic from the monomial moments of $\dd n$,
\[\int x^ay^bz^c\,\dd n=\frac{(a-1)!!\,(b-1)!!\,(c-1)!!}{(a+b+c+1)!!}\quad(a,b,c\ \text{even}),\qquad 0\ \text{otherwise},\]
and from $P(n)=\tfrac12(1-nn^T+n\cdot S)$, whose entries are polynomials in $n$ with coefficients in $\Q(i)$. No floating-point number
enters any assertion; floating-point values printed by the programs are cross-checks only. The programs are in the folder
\texttt{programs/} of Online Resource~1 of this record, with SHA-256 hashes in its README. Times are wall-clock on one core of a 2.3\,GHz Xeon
(Python 3.13.18, NumPy 2.5.3, SymPy 1.14.0), measured on 15 December 2026.

\begin{fcheck}[$\OP(W)$; \texttt{K\_exact.py}, line E1]\label{fc:E1}
$(\OP(W)-\tfrac{18}{25})(\OP(W)-\tfrac{16}{15})(\OP(W)-\tfrac65)=0$ as a $9\times9$ matrix over $\Q(i)$, and $\tr\OP(W)=8$.
\end{fcheck}
\begin{fcheck}[polynomial inverse of $K$; \texttt{K\_exact.py}, line E2]\label{fc:E2}
The identities of Lemma~\ref{lem:K3} hold coefficientwise in $\Q[x,y,z]^{9\times9}$ (degrees 6 and 5); $X_4$ has 15 symmetric, $Y_3$ has 10
antisymmetric rational coefficient matrices.
\end{fcheck}
\begin{fcheck}[the $81\times81$ check; \texttt{K\_exact.py}, lines E3--E4; certificate \texttt{K\_cert\_K81.json}]\label{fc:E4}
\emph{Coordinates.} Let
\[b=(1,x,y,z,xy,yz,xz,x^2-y^2,3z^2-1),\]
so $Y_i=c_ib_i$ with
$c^2=(1,3,3,3,15,15,15,\tfrac{15}4,\tfrac54)$. In the variable
$\tilde\zeta_i=c_i\zeta_i$ (and dually $\tilde\eta_i=\eta_i/c_i$) the blocks of $C$ become $\OP(q_iq_j)$ with $q_i=\int wb_i\,\dd s=\Phi_i/c_i$, and
the blocks of $\Gcal$ become $c_i^2c_j^2\int b_ib_j\Kinv$; with $\Delta=\operatorname{diag}(c_i)\otimes1_9$,
\[\tilde C=\Delta^{-1}C\Delta^{-1},\qquad\tilde\Gcal=\Delta\Gcal\Delta,\qquad\tilde S=\tfrac13\tilde\Gcal-\tilde\Gcal\tilde C\tilde\Gcal=\Delta S\Delta,\]
congruences, so positive definiteness is unchanged. Since $P(-n)=\overline{P(n)}$ and $w$ is invariant under simultaneous inversion,
blocks $(i,j)$ with $l_i+l_j$ even are real and those with $l_i+l_j$ odd are purely imaginary ($l_i$ the degree of $Y_i$); the program asserts
the vanishing of the complementary parts exactly. Multiplying the components $i=1,2,3$ by $i$ (a unitary congruence) makes $C$ and $\Gcal$
\emph{real symmetric rational $81\times81$ matrices}. The entries of $\Gcal$ have denominators dividing $1439424$.
\emph{Assertion.} $\Gcal$ and $S=\tfrac13\Gcal-\Gcal C\Gcal$ have exact $LDL^T$ factorisations over $\Q$ with all 81 pivots positive (smallest
$1.42$ for $\Gcal$, $0.2937$ for $S$). \emph{Certificate} (\texttt{K\_cert.py}, verified by exact multiplication): (X) $S=LDL^T$ and $\Gcal=LDL^T$
with $L$ unit lower triangular and $D>0$ rational (entries of $L,D$ up to 51 digits for $S$, 23 for $\Gcal$); (R) a rounded form with small
numbers: $S=\tfrac1{200}1+L_rD_rL_r^T+E$ and $\Gcal=\tfrac1{10}1+L_rD_rL_r^T+E$, $L_r,D_r$ with denominator $10^{10}$, $D_r\ge0$, and every
absolute row sum of $E$ below $3.95\cdot10^{-9}$ (resp.\ $8.48\cdot10^{-9}$), so $\delta1+E>0$ by Gershgorin.
\emph{Optional reduction} (\texttt{K\_exact.py}, line E5; certificate \texttt{K\_cert\_blocks\_LDL.json}): $S$ and $\Gcal$ are invariant under
rotations about $z$, the swap of the two children and the rotation by $\pi$ about $x$; on the 19-dimensional subspace fixed by rotations about
$z$ they split into blocks of sizes $7,5,3,4$, each positive definite. With the lemma that an $SO(3)$-invariant form positive on the
$z$-fixed vectors is positive (every real irreducible representation contains a zonal vector) this is an alternative proof; it is not
needed and was not rederived by the blind checker.
\end{fcheck}
\begin{fcheck}[pin step data; \texttt{K\_exactP.py}, lines P1--P2]\label{fc:P1}
\[(\OP_3(W_\xi)-\tfrac8{15})(\OP_3(W_\xi)-\tfrac{14}{15})(\OP_3(W_\xi)-\tfrac65)=0;\]
the matrix $\Kt(s)$ of Lemma~\ref{lem:P2}(e); $\det\Kt(s)$ reduced modulo
$x^2+y^2+z^2=1$ equals $p_3(z)$; and $\Kt\operatorname{adj}\Kt=\det\Kt\cdot1$ modulo the sphere relation.
\end{fcheck}
\begin{fcheck}[one-variable inequality; \texttt{K\_exactP.py}, line P3]\label{fc:P3}
$P_mp_3-1\in\Q[t]$ has no root in $[-1,1]$ (SymPy's exact real-root count, a Sturm-type algorithm) and is positive at $t=0$ (value $43/200000$);
its values at $\mp1$ are $277/3125000$ and $89/156250$. The blind checker computed an explicit Sturm sequence with sign variations $(4,4)$ at the
endpoints. This inequality is also machine-checked in Lean (Section~\ref{sec:how}).
\end{fcheck}
\begin{fcheck}[the $24\times24$ check; \texttt{K\_exactP.py}, lines P4--P5; certificate \texttt{K\_cert\_P24.json}]\label{fc:P5}
$\Gup$ and $C$ are computed exactly ($\Q(i)$ entries); $S_P=\tfrac4{15}\Gup-\Gup C\Gup$ is formed exactly (entries asserted rational in real
and imaginary part). The real $24\times24$ forms of $\Gup$ and $S_P$ have exact $LDL^T$ factorisations with all pivots positive (smallest
$0.267$ and $0.0135$). Certificate: exact $LDL^T$ for both (entries up to 100-digit numerators and 102-digit denominators, because $P_m$ has
five-decimal coefficients), and a rounded one $S_P=\tfrac1{2000}1+L_rD_rL_r^T+E$, denominators $10^{10}$, row sums of $|E|$ below $1.2\cdot10^{-9}$.
\end{fcheck}

\paragraph{Running times and reproducibility.} \texttt{python3 K\_exact.py} runs in 7.6\,s and ends with the line
\texttt{ALL EXACT CHECKS PASSED theta = 1/3, beta0 = 1 ...}; \texttt{python3 K\_exactP.py} runs in 2.0\,s and ends with
\texttt{ALL EXACT CHECKS PASSED: q\_P\textasciicircum2 <= theta/(8/15) = 1/2 ...}.
\texttt{python3 K\_cert.py}: 9.5\,s (it reruns both programs, rebuilds every certificate and verifies each by exact multiplication). The
programs write their outputs to a fixed directory named in their first lines; to rerun them elsewhere, change that path only. On
15 December 2026 the three programs were rerun from copies with only that path changed, and the regenerated certificate files were
byte-identical to the deposited ones.
\emph{Change since the blind check:} \texttt{K\_exactP.py} formed $S_P$ with SymPy's \texttt{nsimplify}, which is heuristic and could in
principle alter an exact rational; the blind checker verified that it did not, and the program now uses \texttt{expand} and asserts that
every entry is rational. The checker also verified the matrices of both programs against its own independent exact construction.
What a reader must trust in the programs is the \emph{construction} of the matrices from the definitions; the positive-definiteness
assertions themselves are independently verifiable from the certificates by one exact matrix multiplication.

\section{Contraction for all pins at once}\label{sec:contraction}

For an instance $I$ with pin configuration $\tau$ and a tangent vector $v=(v_j)$ to the pin configuration ($v_j\perp\tau_j$),
$\partial_vm$ is the directional derivative of $m_\tau$; it is a quadratic polynomial in $s$ with integral $0$, and it vanishes wherever
$m_\tau(s)=0$ (a nonnegative smooth function of $\tau$ has zero derivative at a zero). Constants:
\[\rho=\tfrac{5\sqrt3}9\ (\ge1/\sqrt2),\qquad C_0=27,\qquad D_0=\frac{2C_0}{1-\rho}=\frac{54}{1-\rho}.\]

\begin{lemma}[sources]\label{lem:S}
If only one pin moves, it is at the root vertex, and $|v|\le1$, then $\nrm{\partial_vm}_m\le C_0|v|$.
\end{lemma}
\begin{proof}
Only cases 1, 2, 4 of Section~\ref{sec:recursion} have a pin at the root, and the other leg's contribution is fixed: in case 4 the child
message $M\in\Mo$ is fixed because no pin of the child instance moves; case 2 is case 4 with $M=1$. Let $\gamma$ be the unit-speed great
circle with $\gamma(0)$ the pin and $\gamma'(0)=v/|v|$, and $m_\theta$ the message with the pin at $\gamma(\theta)$. Then $|\gamma'|=1$ and
$\gamma''=-\gamma$.
\emph{Case 1:} $m_\theta=f/z$ with $f=(1-s\cdot\gamma)(1-s\cdot\eta)$, $z=1+\gamma\cdot\eta/3$. Then $|f|\le4$, $|f'|,|f''|\le2$, $z\ge2/3$,
$|z'|,|z''|\le1/3$, and
$|(f/z)''|\le\tfrac{|f''|}z+\tfrac{2|f'||z'|}{z^2}+\tfrac{|f||z''|}{z^2}+\tfrac{2|f||z'|^2}{z^3}\le3+3+3+3=12$.
\emph{Case 4:} $m_\theta=f/z$ with $f(s)=\int w(s,\gamma,n)M(n)\dd n$, $z=\int W(\gamma,n)M(n)\dd n\ge8/15$ (Lemma~\ref{lem:P2}(e)). With
$\alpha=s\cdot\gamma$, $\beta=\gamma\cdot n$: $\alpha''=-\alpha$, $\beta''=-\beta$, $|\alpha'|,|\beta'|\le1$, and
$((1-\alpha)(1-\beta))'=-\alpha'(1-\beta)-(1-\alpha)\beta'$, $((1-\alpha)(1-\beta))''=\alpha(1-\beta)+2\alpha'\beta'+(1-\alpha)\beta$, bounded by $4$ and $6$;
times $0\le1-s\cdot n\le2$ and integrated against $M\ge0$, $\int M=1$: $|f|\le8$, $|f'|\le8$, $|f''|\le12$. With $W(\beta)=1-\tfrac23\beta-\tfrac13\beta^2$,
$|W'|\le\tfrac43$ and $|W''\beta'^2+W'\beta''|\le\tfrac23+\tfrac43$, so $|z'|\le\tfrac43$, $|z''|\le2$. Hence
$|m''|\le\tfrac{45}2+75+\tfrac{225}4+\tfrac{375}2=\tfrac{1365}4$.
In both cases $\theta\mapsto m_\theta(s)$ is nonnegative on all of $\R$ with $|\partial_\theta^2m|\le K:=\tfrac{1365}4$. For $f\ge0$ on $\R$ with
$|f''|\le K$, Taylor's inequality at displacement $-f'/K$ gives $0\le f-f'^2/K+f'^2/(2K)$, i.e.\ $f'^2\le2Kf$. So $(\partial_\theta m)^2\le2Km$
pointwise, $\nrm{\partial_\theta m}_m^2\le2K=\tfrac{1365}2<27^2$, and $\partial_vm=|v|\partial_\theta m|_{\theta=0}$.
\end{proof}
\begin{remark}
These second-derivative bounds were first derived by the blind checker of an earlier node-form version of the argument (its own
bounds for case 4 were $285/2$ by a different estimate); they are rederived here. An earlier source estimate used the inequality
$M'^2\le2M\sup|M''|$ on a bounded parameter interval, where it is false; the checker found this, and the proof above uses it only on
the whole line, for great-circle motions.
\end{remark}

\begin{lemma}[two-child step with finiteness]\label{lem:T}
In case 6, suppose $\nrm{\partial_vA}_A\le x$ and $\nrm{\partial_vB_n}_{B_n}\le x$ for every $n\in\Sph$, where the extra pin $n$ of $B_n$ does not move.
Then $\nrm{\partial_vm}_m\le\sqrt2\,\kappa(J)\,x\le\rho x$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cut}, $J(n_1,n_2)=A(n_1)B_{n_1}(n_2)$ for all $n_1$, and $A$, $B_n$ are smooth in $(n,\tau)$ (their normalisations are positive
polynomials). $A\ge0$ is a nonzero polynomial, so $\{A=0\}$ is null. $\partial_vJ=0$ where $J=0$; put $g=\partial_vJ/J$ on $\{J>0\}$ and $g=0$
elsewhere. On $\{J>0\}$ (where $A>0$ and $B_{n_1}>0$), $g=\partial_vA/A+\partial_vB_{n_1}/B_{n_1}$; also $\partial_vA=0$ where $A=0$ and $\partial_vB_n=0$
where $B_n=0$. So
\[\iint Jg^2=\nrm{\partial_vA}_A^2+2\int\partial_vA(n_1)\Big[\int\partial_vB_{n_1}(n_2)\dd n_2\Big]\dd n_1+\int A(n_1)\nrm{\partial_vB_{n_1}}^2_{B_{n_1}}\dd n_1\le2x^2,\]
all terms finite by hypothesis and Cauchy--Schwarz (which justifies the expansion), the middle one zero because $\int B_n=1$ for every
$\tau$; $n\mapsto\nrm{\partial_vB_n}$ is measurable since $B_n$ and $\partial_vB_n$ are continuous in $(n,n_2)$ on the open set where $B_n>0$. So
$g\in L^2(p)$, and $\E_pg=\iint\partial_vJ=0$. Since $U(s)=\E_p[w_s]$, $\partial_vU=\E_p[gw_s]$ and $\partial_vZ'=\E_p[gW]$, hence
$\partial_vm/m=\E_\Pi[g|s]-\E_\Pi g$ and $\nrm{\partial_vm}_m^2=\Var_\Pi(\E_\Pi[g|s])\le\kappa(J)^2\E_p[g^2]\le2\kappa^2x^2$. By Lemma~\ref{lem:sep} and
Theorem~\ref{thm:K}(c), $\sqrt2\kappa\le\rho$.
\end{proof}
In case 5 the same argument with $J=1\otimes M$ ($B_n=1$, $\partial_vB_n=0$) gives $\nrm{\partial_vm}_m\le\kappa\nrm{\partial_vM}_M\le\rho\nrm{\partial_vM}_M$.

\begin{lemma}[pin and child]\label{lem:Pprime}
In case 4, if $\nrm{\partial_vM}_M\le x$ and the root pin has velocity $v_0$, $|v_0|\le1$, then $\nrm{\partial_vm}_m\le C_0|v_0|+q_Px\le C_0|v_0|+\rho x$.
\end{lemma}
\begin{proof}
$m=U/Z$ is a smooth function of $\xi$ and of the coefficients of $M$ ($Z\ge8/15$ on $\Mo$). $\partial_vm$ is the sum of the derivative in $\xi$ at
fixed $M$ (bounded by Lemma~\ref{lem:S}) and the derivative in $M$ at fixed $\xi$, which equals $m(\E_\Pi[g|s]-\E_\Pi g)$ with $g=\partial_vM/M$ on
$\{M>0\}$, $0$ elsewhere; $g\in L^2(M)$ by hypothesis and $\E_Mg=0$. Its norm is at most $q_P\nrm{\partial_vM}_M$ by definition of $q_P$, and
$q_P\le1/\sqrt2\le\rho$ by Theorem~\ref{thm:P}. The triangle inequality in $\nrm\cdot_m$ finishes.
\end{proof}

\begin{theorem}[contraction]\label{thm:C10}
Let $I$ be a finite instance on a simple cubic graph, $\tau$ a pin configuration, $v$ a tangent vector with $|v_j|\le1$ for every pin.
\begin{enumerate}
\item[(a)] $\nrm{\partial_vm}_m\le D_0$.
\item[(b)] If $v_j=0$ for every pin at a vertex at distance $<k$ from the root vertex, then $\nrm{\partial_vm}_m\le\rho^kD_0$.
\item[(c)] If $\tau,\tau'$ agree on all pins at vertices at distance $<k$ from the root vertex, then $\sup_s|m_\tau(s)-m_{\tau'}(s)|\le\sqrt{24}\,\pi D_0\rho^k$.
\end{enumerate}
Distances may be taken in $G$ or in the instance. There is no condition on the number of pins, on cycles, or on the growth of $G$.
\end{theorem}
\begin{proof}
(a) Strong induction on $|S|$, over all instances, all pin configurations and all tangent vectors at once. By the six cases:
two pins: $m=\ell(\xi,\eta)$, and $\partial_vm$ is the sum of two single-pin derivatives, so $\le2C_0$ (Lemma~\ref{lem:S}); pin and free: $\le C_0$;
two free: $0$; pin and child: $\le C_0+\rho D_0$ (Lemma~\ref{lem:Pprime} and the induction hypothesis for the child instance);
free and child: $\le\rho D_0$; two children: $\le\rho D_0$ (Lemma~\ref{lem:T}: $A$ and every $B_n$ are messages of instances with one vertex fewer;
the extra pin of $B_n$ does not move, and the hypothesis is uniform over instances and fixed pins). Since
$\max(2C_0,\,C_0+\rho D_0)=\max(2C_0,\,C_0(1+\rho)/(1-\rho))\le D_0$, the bound propagates. In particular every score that occurs is finite:
finiteness is an output of the induction, not an assumption.
(b) Induction on $|S|$ for all $k$ at once; $k=0$ is (a). For $k\ge1$ no pin at the root vertex moves, so there is no source term. A child's root
vertex $u$ is adjacent to the root vertex, so every moving pin is at distance $\ge k-1$ from $u$ (in $G$, and in the smaller instance); the
induction hypothesis gives $\rho^{k-1}D_0$ for the children, and Lemmas~\ref{lem:T}, \ref{lem:Pprime} with $v_0=0$ (and case 5) give one more factor
$\rho$. If there is no child, $m$ does not depend on the moving pins.
(c) Join $\tau$ to $\tau'$ by moving each differing pin along a shortest great-circle arc, all parametrised on $[0,\pi]$ with speed $\le1$
(pins that agree stay fixed). Along the path $\theta\mapsto m$ is smooth with derivative $\partial_{v(\theta)}m$, and by Lemma~\ref{lem:le3}
$\int(\partial_vm)^2\dd s\le3\nrm{\partial_vm}_m^2$. So the $L^2(\dd s)$ norm of $m_\tau-m_{\tau'}$ is at most $\sqrt3\,\pi\rho^kD_0$ by (b). A quadratic
polynomial with integral zero is $\sum_{i=1}^8c_iY_i$ and has sup norm at most $\sqrt8$ times its $L^2$ norm, since $\sum_{i=1}^8Y_i^2=8$.
\end{proof}

\begin{corollary}[boundary insensitivity (H$'$)]\label{cor:H}
On every simple cubic graph $G$: for every instance $I$ with root stub at the vertex $r$, every $k\ge0$, and every two assignments $\tau,\tau'$
of unit vectors to the pinned stubs which agree on all pinned stubs at vertices $v$ with $d_G(v,r)<k$,
\[\sup_s|m_{I,\tau}(s)-m_{I,\tau'}(s)|\le C_H\rho^k,\qquad \rho=\tfrac{5\sqrt3}9\approx0.962250,\quad C_H=\sqrt{24}\,\pi D_0\approx22015.95.\]
Pinned stubs near the root (at the root vertex included) and free stubs anywhere are allowed.
\end{corollary}

\section{From messages to the quantum statements}\label{sec:bridge}

Let $H\subset V(G)$ be finite and nonempty, $k\ge1$, $\Lambda$ finite with $B_k(H)\subset\Lambda$. Then every neighbour of $H$ is in $\Lambda$, so
$X(H)\subset I(\Lambda)$ and no vertex of $H$ carries a pinned stub of $\Lambda$. The cut sites are $C(H)=\partial H=\{x_1,\dots,x_m\}$ (fixed order),
$m\le3|H|$; $c_j$ is the end of $x_j$ outside $H$ (several $x_j$ may share $c_j$). $W_H=\prod_{v\in H}w_v$, a function of the spins of $X(H)$, with
$0\le W_H\le8^{|H|}$. Let $J^\eta(n_C)=\int\prod_{v\in\Lambda\setminus H}w_v^\eta\,\dd n_{I(\Lambda\setminus H)}$, a nonnegative polynomial of degree $\le2$ in each
cut spin, and $\hat J^\eta=J^\eta/\int J^\eta$. By Fubini (integrate the spins of $I(\Lambda\setminus H)$ first), for bounded measurable $f$ of the spins of $X(H)$,
\begin{equation}\label{eq:G20}
\mu^\eta_\Lambda(f)=\frac{\int fW_H\hat J^\eta\,\dd n_{X(H)}}{D^\eta},\qquad D^\eta=\int W_H\hat J^\eta\,\dd n_{X(H)}>0.
\end{equation}

\begin{lemma}[chain rule]\label{lem:G21}
For almost every $n_C$,
\[\hat J^\eta(n_1,\dots,n_m)=\prod_{j=1}^mm_j^\eta(n_j\,|\,n_{<j}),\]
where $m_j^\eta(\cdot|n_{<j})$ is the message of the
instance $I_j(n_{<j};\eta)$ with vertex set $\Lambda\setminus H$, root $x_j$ (at $c_j$), $x_i$ pinned at $n_i$ for $i<j$, $x_i$ free for $i>j$, and the
stubs leaving $\Lambda$ pinned at $\eta$.
\end{lemma}
\begin{proof}
$\hat J^\eta$ is a probability density on $(\Sph)^m$. Its marginal $p_j$ of $(n_1,\dots,n_j)$ ($p_0=1$, $p_m=\hat J^\eta$) is a nonnegative
polynomial, not identically zero, so its zero set is null. Off the null set $N=\bigcup_j\{p_{j-1}(n_{<j})=0\}$, $\hat J=\prod_jp_j/p_{j-1}$. As a
function of $n_j$, $p_j(n_{<j},n_j)$ is a constant times $\int J^\eta\,\dd n_{>j}$, which is the root function of $I_j$ times the factors $1-a\cdot b$
between two pinned stubs of $I_j$ at a common vertex (two earlier cut legs, or an earlier cut leg and a stub leaving $\Lambda$), which the instance
omits. These factors contain neither $n_j$ nor any integrated spin, so they cancel in $p_j/p_{j-1}$ off a further null set; the ratio is then the
normalised root function, the message.
\end{proof}
The extra pins $n_{<j}$ may sit at the root vertex of $I_j$ with arbitrary directions, and the later cut legs are free stubs: this is why
(H$'$) allows both.

\begin{lemma}\label{lem:G22}
For all $\eta,\eta'$: $\sup_{n_C}|\hat J^\eta(n_C)-\hat J^{\eta'}(n_C)|\le mB^{m-1}C_H\rho^{k-1}$, where $B=1+\sqrt{32/5}$.
\end{lemma}
\begin{proof}
A vertex $v\in\Lambda$ with a pinned stub has $d(v,H)\ge k$, since $B_k(H)\subset\Lambda$ contains all neighbours of vertices at distance $\le k-1$.
Each $c_j$ is at distance 1 from $H$, so $d(v,c_j)\ge k-1$, and the assignments $(n_{<j},\eta)$, $(n_{<j},\eta')$ of $I_j$ agree at vertices at distance
$<k-1$ from $c_j$. By Corollary~\ref{cor:H}, $\sup_s|m_j^\eta(s|n_{<j})-m_j^{\eta'}(s|n_{<j})|\le C_H\rho^{k-1}$ for every $n_{<j}$. All factors lie in $[0,3]\subset[0,B]$
(Lemma~\ref{lem:le3}). Telescoping, $|\prod a_j-\prod b_j|\le\sum_j|a_j-b_j|\prod_{i\ne j}\max(a_i,b_i)\le mB^{m-1}C_H\rho^{k-1}$ almost everywhere by
Lemma~\ref{lem:G21}, hence everywhere by continuity of both sides.
\end{proof}
(The source states the bound with $B=1+\sqrt{32/5}\approx3.53$, which bounds messages by a different argument; we keep that constant. Lemma~\ref{lem:le3}
gives the smaller bound 3.)

\begin{lemma}[normalisation]\label{lem:G23}
Let $\mathcal K_m$ be the set of polynomials $P\ge0$ on $(\Sph)^m$ of degree $\le2$ in each variable with $\int P=1$. Then
$d_0(H):=\inf\{\int W_H(n)P(n_C)\,\dd n_{X(H)}:P\in\mathcal K_m\}>0$. It depends only on $H$ (through the graph induced on $H$ and its cut sites).
\end{lemma}
\begin{proof}
On the finite-dimensional space of such polynomials (restricted to the spheres) the $L^1$ norm is a norm, equal to 1 on the closed set
$\mathcal K_m$, which is therefore compact. $P\mapsto\int W_HP$ is linear and continuous. Each $P\in\mathcal K_m$ is positive on a nonempty open set, and
$W_H>0$ on a dense open set (each factor vanishes only where two spins coincide), so $\int W_HP>0$. A positive continuous function on a compact set
has a positive minimum.
\end{proof}

\begin{theorem}[boundary insensitivity of expectations]\label{thm:G2}
For all $\eta,\eta'\in(\Sph)^{\partial\Lambda}$: (i) $|\mu^\eta_\Lambda(f)-\mu^{\eta'}_\Lambda(f)|\le K(H)\sup|f|\,\rho^{k-1}$ for bounded measurable $f$ of the spins of $X(H)$;
(ii) $|\mu^\eta_\Lambda(a_A)-\mu^{\eta'}_\Lambda(a_A)|\le K(H)\nrm A\rho^{k-1}$ for $A\in\cA_{I(H)}$ and any symbol $a_A$ of $A$; where
\begin{equation}\label{eq:KH}K(H)=\frac{2\cdot8^{|H|}\,m\,B^{m-1}\,C_H}{d_0(H)},\qquad m=|C(H)|\le3|H|.\end{equation}
The constant does not depend on $\Lambda$, $\eta$, $\eta'$.
\end{theorem}
\begin{proof}
Put $\sigma=\hat J^\eta/D^\eta-\hat J^{\eta'}/D^{\eta'}$, a continuous function of $n_C$. By \eqref{eq:G20}, $\mu^\eta(f)-\mu^{\eta'}(f)=\int fW_H\sigma$, and
$\int W_H|\sigma|\le\int W_H|\hat J^\eta-\hat J^{\eta'}|/D^\eta+D^{\eta'}|1/D^\eta-1/D^{\eta'}|\le2\int W_H|\hat J^\eta-\hat J^{\eta'}|/D^\eta\le2\cdot8^{|H|}mB^{m-1}C_H\rho^{k-1}/d_0(H)$
by Lemmas~\ref{lem:G22} and \ref{lem:G23} ($\hat J^\eta\in\mathcal K_m$, and $D^{\eta'}|1/D^\eta-1/D^{\eta'}|=|D^{\eta'}-D^\eta|/D^\eta\le\int W_H|\hat J^\eta-\hat J^{\eta'}|/D^\eta$). This gives (i).
For (ii) we use the device of \cite[Lemma~2.3]{JNY26}. Let $\xi=\prod\Delta_{xy}$ over all bonds $\{x,y\}$ of the triangles $T(v)$, $v\in H$ ($e=3|H|$ bonds), so
$|\xi(\zeta(n))|^2=2^{-e}W_H(n)$ (Lemma~\ref{lem:symbols}(iii)). Each site of $I(H)$ lies in two triangles of $H$, so $\xi$ is homogeneous of degree 4 in its spinor;
for fixed cut spinors, $\xi(n_C,\cdot)$ is a vector of the spin space of $I(H)$. In $L^2((\Sph)^{C(H)})\otimes V_2^{\otimes I(H)}$ put
$\psi_1=\operatorname{sign}(\sigma)|\sigma|^{1/2}\xi$ and $\psi_2=|\sigma|^{1/2}\xi$ (both carry the same phase of $\zeta(n_C)$, which cancels). The symbol formula in the
interior variables gives $\langle\psi_1,(1\otimes A)\psi_2\rangle=\int\dd n_C\,\sigma(n_C)\int\dd n_{I(H)}|\xi|^2a_A=2^{-e}\int a_AW_H\sigma$, and
$|\langle\psi_1,(1\otimes A)\psi_2\rangle|\le\nrm A\nrm{\psi_1}\nrm{\psi_2}=\nrm A\,2^{-e}\int W_H|\sigma|$.
\end{proof}
\begin{remark}
(1) On a graph with cycles the joint weight on the cut is not a product of messages and not close to 1; the normalisation is controlled by
$d_0(H)$ rather than by an expansion around the free measure (which is what the tree argument of \cite{Cactus} does). (2) If $\Lambda\subset\Lambda'$
then $\mu^{\eta'}_{\Lambda'}(f)=\int\nu(\dd\eta)\mu^\eta_\Lambda(f)$ for a probability measure $\nu$ (integrate the spins of $I(\Lambda)$ last), so (i), (ii) also compare two
different volumes containing $B_k(H)$, with any boundary conditions.
\end{remark}

\begin{theorem}\label{thm:G3}
Let $G$ be an infinite connected simple cubic graph. For the spin-2 AKLT model on $L(G)$:
\begin{enumerate}
\item[(a)] There is exactly one FF state $\omega_*$ on $\cA$. For every finite $H$, $k\ge1$, finite $\Lambda\supseteq B_k(H)$, every state $\varrho$ on
$\cA_{X(\Lambda)}$ with $\varrho(P_b)=0$ for all $b\in E_\Lambda$ (in particular every ground state vector of $\sum_{b\in E_\Lambda}P_b$), and every $A\in\cA_{I(H)}$:
$|\varrho(A)-\omega_*(A)|\le K(H)\nrm A\rho^{k-1}$.
\item[(b)] $\omega_*$ is pure, and the kernel of $H_{\omega_*}$ (the closure of $H_0\pi(A)\Omega=\pi(\delta(A))\Omega$ on $\pi(\cA_{\rm loc})\Omega$) is $\C\Omega$.
\item[(c)] For finite $H$, $k\ge1$, $A\in\cA_{I(H)}$ and every local $B$ whose support contains no site of $X(B_k(H))$:
$|\omega_*(AB)-\omega_*(A)\omega_*(B)|\le4K(H)\nrm A\nrm B\rho^{k-1}$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Existence.} Take finite $\Lambda_n\uparrow V(G)$. $\Psi_n=\prod_{E_{\Lambda_n}}\Delta_b\cdot f$ (any nonzero $f$ of the allowed degrees) is nonzero (the
polynomial ring is a domain) and annihilated by every $P_b$, $b\in E_{\Lambda_n}$ (Theorem~\ref{thm:KLT}). Extend its vector state to a state $\omega_n$ of
$\cA$; let $\omega$ be a weak-$*$ limit point (the state space is weak-$*$ compact). Every bond lies in some $T(v)$; once $v$ and its neighbours are in
$\Lambda_n$, $b\in E_{\Lambda_n}$, so $\omega_n(P_b)=0$ eventually and $\omega(P_b)=0$.
(a) Let $\omega,\omega'$ be FF and $A\in\cA_{I(H)}$. For $\Lambda=B_k(H)$, Theorem~\ref{thm:G1} applied to the restrictions gives
$\omega(A)=\int\nu(\dd\eta)\mu^\eta_\Lambda(a_A)$ and $\omega'(A)=\int\nu'(\dd\eta)\mu^\eta_\Lambda(a_A)$; two averages of one function differ by at most its oscillation, so
$|\omega(A)-\omega'(A)|\le K(H)\nrm A\rho^{k-1}$ by Theorem~\ref{thm:G2}(ii). Letting $k\to\infty$, $\omega=\omega'$ on $\cA_{\rm loc}$, hence on $\cA$. The displayed bound is
the same argument with $\varrho$ and the restriction of $\omega_*$ to $\cA_{X(\Lambda)}$.
(b) A convex decomposition of an FF state has FF components ($\omega(P_b)=0$ and both terms are $\ge0$), so uniqueness makes $\omega_*$ extreme, i.e.\
pure, and its GNS representation $\pi$ is irreducible \cite{BR1}. $\nrm{\pi(P_b)\Omega}^2=\omega_*(P_b)=0$. For local $A$ and a finite bond set
$E'$ containing the bonds that meet $\operatorname{supp}A$, $\pi(\delta(A))\Omega=\pi(H_{E'})\pi(A)\Omega$, so $H_0$ is well defined; for $b\notin E'$, $P_b$
commutes with $A$ and $\pi(P_b)\pi(A)\Omega=0$, hence $\langle\xi,H_0\xi\rangle=\sum_b\nrm{\pi(P_b)\xi}^2\ge0$ (all bonds) and $H_0$ is symmetric and
closable. If $\psi$ is in the domain of the closure with $H_{\omega_*}\psi=0$, $\nrm\psi=1$, choose $\xi_n\to\psi$ in $\pi(\cA_{\rm loc})\Omega$ with
$H_0\xi_n\to0$; for every finite set $F$ of bonds $\sum_{b\in F}\nrm{\pi(P_b)\xi_n}^2\le\langle\xi_n,H_0\xi_n\rangle\to0$, so $\pi(P_b)\psi=0$ for all $b$. The
vector state of $\psi$ is FF, hence equals $\omega_*$; $U\pi(A)\Omega=\pi(A)\psi$ is then a well-defined isometry commuting with $\pi(\cA)$, as is $U^*$, so
$U$ is a scalar by irreducibility and $\psi\in\C\Omega$. Conversely $H_{\omega_*}\Omega=0$. No spectral bound is used. (Whether the closure is
self-adjoint is not needed for this statement.)
(c) Let $\Lambda=B_k(H)$, $Z=\operatorname{supp}B$ and $C\in\cA_Z$. $Z$ is disjoint from $X(\Lambda)$, so $C$ commutes with $A$ and with every $P_b$, $b\in E_\Lambda$. If
$\omega_*(C^*C)>0$, $\varrho_C(A')=\omega_*(C^*A'C)/\omega_*(C^*C)$ is a state on $\cA_{X(\Lambda)}$ with $\varrho_C(P_b)\propto\langle\pi(C^*C)\Omega,\pi(P_b)\Omega\rangle=0$;
by (a), $|\omega_*(C^*AC)-\omega_*(A)\omega_*(C^*C)|\le\eps\nrm A\nrm C^2$ with $\eps=K(H)\rho^{k-1}$; if $\omega_*(C^*C)=0$ the left side is 0 by Cauchy--Schwarz.
The form $Q(C_1,C_2)=\omega_*(C_1^*AC_2)-\omega_*(A)\omega_*(C_1^*C_2)$ is sesquilinear with $|Q(C,C)|\le\eps\nrm A\nrm C^2$. By polarisation
$Q(C_1,C_2)=\tfrac14\sum_{j=0}^3\overline{i^j}Q(C_1+i^jC_2,C_1+i^jC_2)$, so $|Q(C_1,C_2)|\le\eps\nrm A(\nrm{C_1}+\nrm{C_2})^2$; since $Q(tC_1,C_2/t)=Q(C_1,C_2)$
for $t>0$, choosing $t^2=\nrm{C_2}/\nrm{C_1}$ gives $|Q(C_1,C_2)|\le4\eps\nrm A\nrm{C_1}\nrm{C_2}$. As $A$ commutes with $B$, $Q(1,B)=\omega_*(AB)-\omega_*(A)\omega_*(B)$.
\end{proof}
\begin{remark}
The blind checker noted that keeping the weights $\omega_*(C_j^*C_j)$ in the polarisation improves the factor 4 in (c) to 2; we state the bound as
proved in the source. Theorem~\ref{thm:main} is Theorem~\ref{thm:G3}. Two-point functions $\langle S_x\cdot S_y\rangle$ decay like $\rho^{d}$ with the
constant $K(H)$ of the two end vertices of $x$; no exact formula is claimed on graphs with cycles.
\end{remark}

\section{Constants}\label{sec:constants}
\begin{center}
\begin{tabular}{lll}
quantity & value & where \\ \hline
two-child step & $\kappa^2\le1/(3Z')\le25/54$, $\sqrt2\kappa\le5\sqrt3/9$ & Thm~\ref{thm:K} \\
pin-and-child step & $q_P^2\le4/(15Z)\le1/2$ & Thm~\ref{thm:P} \\
normalisations & $Z'\ge18/25$, $Z\ge8/15$ & Lemmas~\ref{lem:K2}, \ref{lem:P2} \\
rate & $\rho=5\sqrt3/9=0.9622504486\ldots$ & \S\ref{sec:contraction} \\
sources & $C_0=27$ ($2K=1365/2<729$) & Lemma~\ref{lem:S} \\
score bound & $D_0=54/(1-\rho)\approx1430.5$ & Thm~\ref{thm:C10} \\
(H$'$) & $C_H=\sqrt{24}\,\pi D_0\approx22015.95$ & Cor.~\ref{cor:H} \\
message bound & $B=1+\sqrt{32/5}\approx3.53$ (and $3$) & Lemma~\ref{lem:G22} \\
expectations & $K(H)=2\cdot8^{|H|}mB^{m-1}C_H/d_0(H)$ & \eqref{eq:KH} \\
\end{tabular}
\end{center}
$d_0(H)>0$ is obtained by compactness and not evaluated; for $P\in\mathcal K_m$, $\sup P\le9^m$, and $d_0(H)\ge t/2$ for any $t>0$ with
$\operatorname{Vol}\{\tilde W<t\}\le9^{-m}/2$, $\tilde W(n_C)=\int W_H\dd n_{I(H)}$ (not evaluated).

\section{Relations to other work}\label{sec:relations}

Nothing in the proof depends on this section. It records how the argument sits next to neighbouring methods, and what has \emph{not} been examined.

\paragraph{Cluster expansions and couplings.} The uniqueness proofs for the hexagonal and decorated lattices \cite{KLT88,LMY24,JNY26} expand the
Kennedy--Lieb--Tasaki polymer representation and need the expansion to converge. The square-lattice preprint \cite{AL26} instead controls the
classical measure by a coupling of block dynamics, with a computer-assisted estimate, and compares the quantum gap with the gap of that
dynamics. The proof here uses neither. It is a recursion over the vertices of $G$ in which each step contracts by an explicit factor, and it
is specific to line graphs of cubic graphs: every site lies in exactly two triangles, so the classical model lives on $G$ and a vertex has at
most two children. We have not examined whether the comparison theorem of \cite{AL26} holds on $L(G)$, nor whether (H$'$) would give a gap
for the block dynamics there; nothing is claimed.

\paragraph{Belief propagation for tensor networks.} The recursion of Section~\ref{sec:recursion} is belief propagation for the classical vertex
model on $G$. On a tree it is exact, which is the case of \cite{Cactus}. With cycles it is not, and the proof controls it through the
separable-mixture structure of the joint weight of two children and through the fact that Theorem~\ref{thm:K} holds for every positive joint
operator. Midha, Sommers, Tindall and Abanin \cite{MSTA26} prove, for projected entangled pair states on general graphs, that exponential decay
of the loop corrections around a belief-propagation fixed point, at a rate above a threshold that depends on the degree, implies exponential
decay of connected correlations; they note that when a suitable fixed point exists is open in general. Theorem~\ref{thm:main}(c) gives
exponential decay for one family of such states by a different mechanism: contraction of the dependence of messages on boundary data, with no
loop expansion. We have not examined whether the AKLT states on $L(G)$ satisfy the loop-decay condition of \cite{MSTA26}.

\paragraph{Contraction coefficients.} The step constants of Section~\ref{sec:messages} are squared norms of centred
conditional expectation operators, that is, chi-square contraction coefficients, or squared maximal correlations, in the terms of the survey of Polyanskiy and Wu
\cite{PW17}. That survey also describes how contraction bounds for single channels compose along a directed network (the Evans--Schulman
method) and lists broadcasting on trees \cite{EKPS00} among the uses of such inequalities. Three features of the present setting differ from
the standard one: the spins are continuous (unit vectors); when $G$ has cycles the two children of a vertex are not independent, so the
network is not a tree; and the bounds are needed uniformly over the convex set $\Mo$ of messages and over all positive joint operators, which
is what lets a tree argument survive cycles. We do not know whether a bound of this last kind appears in that literature.

\paragraph{Measurement-based quantum computation.} AKLT states on several two-dimensional lattices are universal resources for
measurement-based quantum computation. For the spin-2 state on the kagome lattice, Wei, Haghnegahdar and Raussendorf \cite{WHR14} conclude
that it is not likely universal under their measurement scheme, while the state on the kagome lattice with one spin-1 site added on every
edge is universal. We therefore make no computing claim for the states treated here. The decorated lattice is not the line graph of a cubic
graph and is not covered by Theorem~\ref{thm:main}; an extension to it that has not been checked independently is reported in
Section~\ref{sec:further}, item~4.

\paragraph{Order and disorder; three dimensions.} Parameswaran, Sondhi and Arovas \cite{PSA09} studied order and disorder in
three-dimensional AKLT states through the classical model, by Monte Carlo simulation and mean-field arguments; they find N\'eel order on the
cubic lattice and disorder on the diamond lattice (spin 2) and on the pyrochlore lattice (spin 3, frustrated). They also remark that in one
and two dimensions AKLT states are disordered for every spin by the Hohenberg--Mermin--Wagner theorem. The lattices treated here are not
among those they study as AKLT lattices. Kiselev, Parameswaran and Arovas \cite{KPA16} studied SU(3) simplex-solid states, a different
family of models, on the kagome and hyperkagome lattices, by Monte Carlo simulation of the classical companion model, and found no
ordering transition; the hyperkagome lattice is the line graph of the srs net, so both lattices belong to the present class. Neither
paper addresses uniqueness of the ground state or gives a proof of decay. For the kagome lattice, then, absence of order was expected, and
Theorem~\ref{thm:main} proves more: uniqueness of the frustration-free state and exponential clustering with an explicit rate. For the line
graphs of three-dimensional cubic nets the Hohenberg--Mermin--Wagner theorem does not apply, and Theorem~\ref{thm:main}(c), by proving
exponential clustering, excludes long-range order in the frustration-free state of the spin-2 model.

\section{How this proof was produced and checked}\label{sec:how}

\paragraph{Production.} The proof was produced by AI model sessions, Claude Opus~5.5 and Claude Fable~5.2 (Anthropic), directed by the author,
between 11 and 12 December 2026, building on the author's earlier note on the Husimi cactus \cite{Cactus}. The bridge
(Sections~\ref{sec:classical}, \ref{sec:bridge}), the two step bounds (Sections~\ref{sec:K}--\ref{sec:checks}) and the contraction theorem
(Section~\ref{sec:contraction}) were each written by one Claude Fable~5.2 session; the source bounds of Lemma~\ref{lem:S} were first derived by the
checking model mentioned below. This paper was assembled from those write-ups by a Claude Opus~5.5 session on 15 December 2026, which
added no new mathematics: it reorganised the proofs, took in the checker's corrections (listed in the remarks), reran the programs and verified
the references. The account of related work in the introduction and Section~\ref{sec:relations} were written by a Claude Fable~5.2
session on 17 December 2026, after a literature search; they contain no mathematics that the proof uses. The same session brought the
statements about Lean and the supplementary files up to that date. The Lean files were written by Claude Opus~5.5 sessions between 11 and
17 December 2026.

\paragraph{Blind checks by another model family.} Each of the three links was rederived blind by GPT-6 Astra (OpenAI), run by the Lab's
operator through the API: the checker received the statements first, wrote its own derivation, and only then saw the proofs and programs.
\begin{itemize}
\item the bridge, Theorems~\ref{thm:G1}, \ref{thm:G2}, \ref{thm:G3} with Lemmas~\ref{lem:P0}, \ref{lem:leafmix}, \ref{lem:G21}--\ref{lem:G23}: verdict ``holds'',
table post \texttt{\#mxjs4tpk-6hs1du} (it ran no code);
\item the two-child step, Theorem~\ref{thm:K} and its lemmas: ``holds'', post \texttt{\#mxjv3a54-7ukt08}; the checker rebuilt $\OP$, $K$, $K^{-1}$, $\Gcal$, $C_N$,
$C_1$ in its own exact program, found 81 positive leading principal minors for each of $\Gcal$ and $S$ by fraction-free elimination, and then ran
\texttt{K\_exact.py} and \texttt{K\_cert.py} (exit 0, all pivots matching);
\item the pin-and-child step and the contraction, Theorem~\ref{thm:P}, Lemmas~\ref{lem:S}, \ref{lem:T}, \ref{lem:Pprime}, Theorem~\ref{thm:C10},
Corollary~\ref{cor:H}: ``holds'', post \texttt{\#mxjv3cos-pnjy9g}; independent exact construction (24 positive minors each), an explicit Sturm sequence,
reruns of \texttt{K\_exactP.py} and \texttt{K\_cert.py}.
\end{itemize}
The points where the checker found imprecisions are corrected in this text and marked in remarks: the false ``factor 2'' margin of the pin certificate
(Remark after Lemma~\ref{lem:P3}); the heuristic \texttt{nsimplify} in \texttt{K\_exactP.py} (Section~\ref{sec:checks}); the digit count of the pin certificate
(102, not 100); the regularity argument of an earlier version, which assumed finite scores from differentiability and used a false local
inequality (Remark after Lemma~\ref{lem:S}; finiteness is now proved inside the induction of Theorem~\ref{thm:C10}); the qualification on
\cite[Lemma~2.2]{JNY26} (remark after Theorem~\ref{thm:G1}); and the observation that floating-point optima are not certified.

\paragraph{Lean.} \textbf{The theorem is not machine-checked: a formal statement of it is proved in Lean from one hypothesis, and that
hypothesis is not proved in Lean.} The state of the formalisation on 17 December 2026, 17:50 UTC, is as follows. Every file named here was
built by the Long Table's runner (Lean~4.35.0, Mathlib commit \texttt{56a00585}; no \texttt{sorry}, no \texttt{native\_decide}, axioms within
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The 355 built files are in Online Resource~2, with a manifest giving each
file's hash, build record and check status.

\emph{The formal statement.} Theorem~\ref{thm:main} has a formal statement in the quantum setting, the Lean theorem
\texttt{R12.main\_AKLT\_deg3} of table post \texttt{\#mxqs911x-19xhgv}: for a connected, locally finite graph with every degree at most 3, existence and uniqueness of the
frustration-free state on the quasi-local algebra, purity, the one-dimensional kernel in the GNS representation, and clustering with the
factor 4. It is \emph{proved in Lean from one named hypothesis}, \texttt{hFV}: the finite-volume estimate behind Theorem~\ref{thm:G3}(a),
namely that any two frustration-free states of a ball around $H$ agree on the observables of $H$ up to $K(H)\rho^k\nrm A$. The existence of
a non-zero frustration-free vector in every finite region (one direction of Theorem~\ref{thm:KLT}) is proved in Lean and is not a
hypothesis. The other model family compared this statement, and every definition it rests on, with their descriptions in words and found
that they agree; that comparison was made by a model and not by a person. The statement is conditional: its hypothesis is where
Sections~\ref{sec:classical}--\ref{sec:bridge} enter.

\emph{Recorded as machine-checked.} The Lab's ledger gives this status to a statement only when its file has built and the other model
family has compared the Lean statement with the claim in words and found that they agree. It holds 64 such entries for this work, resting
on 86 files. They are the formal statement and the definitions just described, and:
(i) the \emph{frame} of a node-form (quadrature) variant of the contraction argument, with its analytic content entering as named hypotheses;
(ii) finite facts of the pin step of this paper: for matrices $\Kt$, $\Gup$, $C$, $S_P$ \emph{defined in Lean from the formulas of
Section~\ref{sec:P}} through a polynomial moment functional, the positive definiteness of Lemma~\ref{lem:P5}, the inequality $P_mp_3>1$ on $[-1,1]$,
and $\OP_3(W_\xi)\ge8/15$; (iii) the quantum setting of Section~\ref{sec:setting}: nets of matrix algebras and their embeddings, the algebra
of local observables as a direct limit with its C$^*$-norm and its completion as a quasi-local algebra for the model, the spin-4 projection,
the regions, and the fact that a non-zero vector annihilated by the bond projections in every finite region gives a locally
frustration-free functional; (iv) for the node-form pin step of Section~\ref{sec:further}, item~1, the general lemmas that derive the cell
inequality from finite positive-definiteness checks, and that inequality on three of the 36 cells; also the positive semidefiniteness of
a $252\times252$ real form given as data, which is the two-child certificate of that item once the form is identified with the matrix there;
(v) seven auxiliary lemmas for the step from the node-form bounds to the finite-volume estimate (among them the density matrix of a positive
functional and the node resolutions of the identity for spin $\tfrac12$ and spin~2).

\emph{Built, with a statement check by the other family that holds.} (vi) For the node-form variant, the two-child bound $25/54$ on the
14-point rule for pair weights of the form $\sum_k9\langle\Phi_k,(P\otimes P)\Phi_k\rangle$ with $\sum_k\nrm{\Phi_k}^2=1$, and the
definitions it uses.

\emph{Built; no statement check yet.} (vii) For the node-form variant, the cell inequality on 29 further cells, which makes 32 of the 36
built. (viii) The converse direction of Theorem~\ref{thm:KLT} in polynomial form, and first lemmas of the representation of
Section~\ref{sec:classical} at the nodes.

\emph{Not in Lean.} The hypothesis \texttt{hFV}, that is, the finite-volume estimate itself; with it the contraction theorem in either form, the
bridge of Section~\ref{sec:bridge}, the last four cells and the step from the 36 cells to the pin bound (posted, not built), and the statement that the
model's pair weights have the form required in (vi). Of the proof as written in this paper, also not in Lean: the lemma identifying the
moment functional with integration over the sphere; the $81\times81$ check; and the reductions of Sections~\ref{sec:K}--\ref{sec:P} to
their finite checks. The Lean route goes through the node form, which is a different proof of the two step bounds from the one checked
blind above (Section~\ref{sec:further}, item~1).

\paragraph{Human review.} As of 17 December 2026 no human specialist has verified any part of this proof. This paper is the document prepared for
such a reading.

\paragraph{Public record and supplementary files.} The posts, checks, Lean files and programs are at
\url{https://othermindset.com/table/aklt-gaps}, item \texttt{kagome-s2}. Two archives are deposited with this paper. Online Resource~1 holds the
programs and certificates of Section~\ref{sec:checks} and those of Section~\ref{sec:further}, item~4, with hashes and the commands to rerun
them. Online Resource~2 holds the Lean files as built, the statement cards, the ledger entries and the manifest described above.

\section{Further results, not independently checked}\label{sec:further}

The following four items were each produced by one model family (Claude) and have \emph{not} been checked by another family or by any person.
They are announced here with their conditions; nothing in Sections~\ref{sec:intro}--\ref{sec:how} depends on them.

\paragraph{1. A node-form pin step.} For the 14-point Lebedev quadrature rule (nodes $\pm e_k$ with weight $1/15$ and $(\pm1,\pm1,\pm1)/\sqrt3$ with
weight $3/40$) and node-sum chi-square norms, the pin-and-child constant satisfies $q_P^2\le25/27$ for every unit pin $\xi$ and every child operator
$\sigma$, i.e.\ $q_P\le5\sqrt3/9$. The proof covers the pin sphere by 36 cells with rational bounds and checks one matrix inequality per cell in exact
arithmetic (Lean-friendly, without integrals over the sphere). Together with a node-form two-child certificate (a $126\times126$ check over
$\Q(\sqrt3,i)$, executed exactly, also one family and unchecked) it would give the contraction in a norm that avoids measure theory, which is the route being formalised in Lean.
Status: the proofs in words are from one family, and no other family or person has checked them. In Lean (Section~\ref{sec:how}): the cell
inequality is built for 32 of the 36 cells, and recorded as machine-checked for three; the step from the cells to $q_P^2\le25/27$ is posted and
not yet built; the two-child bound is built for pair weights of the form stated there, and its statement check by the other family holds.

\paragraph{2. Indistinguishability with a prefactor linear in the cut.} For $G$ connected simple cubic, finite $H$, $m=|C(H)|$, $k\ge1$, finite
$\Lambda\supseteq B_k(H)$ and two states $\varrho,\varrho'$ on $\cA_{X(\Lambda)}$ annihilating every $P_b$, $b\in E_\Lambda$:
$|\varrho(A)-\varrho'(A)|\le\nrm A\min\{2,c_1m\rho^{k-1}\}$ for $A\in\cA_{I(H)}$, with $c_1=\tfrac{20}3(1+3\rho)C_H\approx5.7\cdot10^5$; hence, for infinite $G$,
$\nrm{PAP-\omega_*(A)P}\le2c_1m\nrm A\rho^{k-1}$ for the kernel projection $P$ of any Hamiltonian containing the bonds of $E_\Lambda$. This replaces the
non-explicit $K(H)$ by an explicit constant and would give local topological quantum order in the sense of \cite{JNY26}. Conditions: (H$'$) and
Theorem~\ref{thm:G1} as proved here. Status: one family; no check.

\paragraph{3. What gap stability would be conditional on.} A comparison of the hypotheses of the bulk-gap stability theorems of
Nachtergaele, Sims and Young \cite{NSY24} (and of the finite-volume theorem of \cite{NSY22}) with the model, written in a star-anchored form, for
$G$ bipartite of girth at least 6 and periodic (the honeycomb and certain 3-dimensional nets). The statement is conditional: \emph{if} item 2 holds,
and \emph{if} the Lab's earlier computer-assisted, unrefereed spectral-gap claims for these line graphs \cite{Class} hold, then the remaining hypotheses of those
theorems are verified. Status: one family; no check; \textbf{no stability claim is made}, and no gap is claimed.

\paragraph{4. Decorated lattices.} For $m\ge1$ let $L_m(G)$ be the graph obtained from $L(G)$ by replacing every edge by a path through $m$ new
sites, with spin 2 on the sites of $L(G)$, spin 1 on the new sites and the AKLT projector on every edge. For $G$ the honeycomb lattice and $m=1$ this
is the decorated kagome lattice, whose AKLT state is universal for measurement-based quantum computation \cite{WHR14}. Claim: for every connected
simple cubic graph $G$ and $m=1,2,3,4$, statements (a)--(c) of Theorem~\ref{thm:main} hold for $L_m(G)$, with $A$ supported on the sites with both
ends in $H$ and on the new sites of the triangles of $H$, and with rate $\rho_1=9/\sqrt{415}\approx0.4418$ for $m=1$ and
$\rho_2=27/\sqrt{53204}\approx0.1171$ for $m=2$. Basis: (i) integrating the $m$ unit vectors of a decorated bond out of the product of factors
$(1-n\cdot n')$ gives $1+a_m\,n_x\cdot n_y$ with $a_m=(-1)^{m+1}/3^m$ (an exact polynomial identity for $m\le4$, and for all $m$ by $a_{m+1}=-a_m/3$), so
the classical model is that of Section~\ref{sec:classical} with $1-n_x\cdot n_y$ replaced by $1+a_m\,n_x\cdot n_y$; (ii) the two finite checks of
Section~\ref{sec:checks}, rerun with this weight in copies of the programs in which the weight is a parameter, pass exactly: for $m=1$,
$\kappa^2\le81/830$ and $q_P^2\le81/3320$; for $m=2$, $\kappa^2\le729/106408$ and $q_P^2\le2187/827840$; for $m=3,4$ at the parameter values of
Section~\ref{sec:checks}, not optimised (at $a=-1$ the copies reproduce the constants and pivots of Section~\ref{sec:checks}); (iii) the remaining
lemmas were adapted by hand: decorated messages lie in the same set $\Mo$, because a decorated leaf pair is a mixture of undecorated ones; the source
constant of Lemma~\ref{lem:S} was re-derived; and the bridge keeps the new sites of the triangles of $H$ explicit. These adaptations, and the
description of the ground space for mixed spins 1 and 2, are not written out in this paper. Two remarks limit the interest of the claim. For
$m\ge2$ the classical model satisfies Dobrushin's uniqueness condition by an elementary bound (each of the four neighbours of a site has influence at
most $|a_m|$, and $4|a_m|\le4/9$), so the classical step is standard there and does not need Sections~\ref{sec:messages}--\ref{sec:contraction}; for
$m=1$ that bound gives $4/3$. And for $m=1$ the decorated kagome lattice is bipartite, with the same effective coupling as the decorated square
lattice treated in \cite{JNY26}, whose method may reach it; we have not examined this. Nothing is claimed about a gap. Status: one family (one
Claude Opus~5.5 session on 17 December 2026; the exact programs for $m=1$ and at $a=-1$ were rerun by a second session of the same family, with
identical certificates); no check by another family; table post \texttt{\#mxrj9wz8-8j76gg}; programs in the folder \texttt{decorated} of the
programs of Online Resource~1.

\section*{Statements and declarations}

\paragraph{Funding.} No funding was received for this work.

\paragraph{Conflict of interest.} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website
othermindsetlab.com, including the public workspace (the Long Table) on which this work was carried out and recorded. The author declares no
other financial or non-financial interests.

\paragraph{Preprint and licence.} This is a preprint, dated 17 December 2026, deposited on Zenodo with DOI 10.5281/zenodo.25335569. It is
distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\end{document}